\documentclass[12pt,letterpaper]{article}
\usepackage[margin=1.22in,headheight=17pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,booktabs,array,longtable,tabularx,xcolor,microtype,fancyhdr}
\usepackage[hyphens]{url}
\usepackage{hyperref}
\definecolor{ink}{HTML}{172C46}
\definecolor{link}{HTML}{145D75}
\hypersetup{pdfauthor={David Ganz},colorlinks=true,linkcolor=ink,citecolor=link,urlcolor=link,bookmarksnumbered=true}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{example}[theorem]{Example}

\newtheorem{question}[theorem]{Question}

\newtheorem{remark}[theorem]{Remark}
\allowdisplaybreaks[2]
\newcommand{\runningtitle}{Research manuscript}
\newcommand{\front}[2]{\hypersetup{pdftitle={#1}}\thispagestyle{plain}
\begin{center}\textcolor{link}{\rule{\linewidth}{1.1pt}}\par\vspace{1.1em}
{\LARGE\bfseries\color{ink}#1\par}\vspace{1.2em}
{\large David Ganz\par}\vspace{.5em}
{\small December 2026\par}
\end{center}
\begin{abstract}\noindent #2\end{abstract}
\par\vfill
\begin{quotation}\small
\noindent\textcolor{link}{\rule{\linewidth}{.5pt}}\par\medskip
\noindent\textbf{Keywords.} graph packing, bipartite graph, perfect matching, permanent, random permutation, Lovász local lemma, universality, graph embedding.\par\medskip
\noindent\textbf{2020 Mathematics Subject Classification.}
Primary 05C35. Secondary 05C70, 05C60, 05A16, 60C05.
\end{quotation}\clearpage
\tableofcontents\clearpage}

\renewcommand{\runningtitle}{Counting bipartite graph packings}
\begin{document}
\front{Counting bipartite graph packings near the logarithmic degree threshold}{Let $H,F$ have order $n$ and maximum degrees at most $d,D$, respectively, with $H$ bipartite. Put $m=\min(d,D)$. For sufficiently large $m$ we prove that the graphs pack if $dD/n\le\log m-4\log\log m$. With 6 in place of 4 we obtain at least $n!\exp(-2|E(H)||E(F)|/n^2-o(n))$ packing bijections. The exponential cost is attained up to $o(n)$ for some pairs. We also count completions of typical first placements, allow a dense system of lists with a spectral gap on one side, and treat conflicts depending on both edge colours. Our proof estimates a high trace moment of a compensated incidence matrix after conditioning a permutation. A second scale for neighborhood intersections separates the cost of identifying positions of a walk from the smaller correlations among the surviving positions. A cut argument turns the moment estimate into a fractional matching with controlled entries. We give examples in which a typical first placement fails at a product below $n\log m$ although a packing exists.}
\newcommand{\Prb}{\mathbb P}
\newcommand{\Ex}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\per}{\operatorname{per}}
\newcommand{\good}{\mathcal G}
\newcommand{\cB}{\mathcal B}
\newcommand{\Ent}{\operatorname{Ent}}
\section{The packing count}\label{sec:main}

A packing of two simple graphs $H,F$ of order $n$ is a bijection
$\sigma:V(H)\to V(F)$ such that $\sigma(x)\sigma(y)$ is a nonedge
of $F$ whenever $xy$ is an edge of $H$. Write $P(H,F)$ for the
number of these bijections. Thus isolated vertices are labelled, and
different bijections are counted even when they produce the same copy
of $H$. Equivalently, $P(H,F)$ counts spanning embeddings of $H$ into
the complement of $F$.

Suppose a uniformly random bijection sends, on average, $u$ edges to
edges. How much probability must remain for sending \emph{no} edges
to edges? There can be deterministic obstructions even when $u$ is
linear in $n$. For bipartite $H$ we obtain a lower bound with the cost
$u$ in the exponent in a range that allows $u$ to be of order $n\log n$.

Throughout, degree bounds $d,D$ are positive integers. They need not be
attained. Use the notation
\[
 m=\min(d,D),\qquad M=\max(d,D),\qquad
 L=\log m,\qquad \ell=\log L,\qquad \lambda=dD/n.
\]
All logarithms are natural. Assertions with these logarithms concern
sufficiently large $m$. The estimates will hold uniformly in $n$,
including when $m$ grows arbitrarily slowly relative to $n$.
Write $e(H)=|E(H)|$ and put
\[
 \Phi(H,F)=2e(H)e(F)/n^2.
\]
The mean $u$ just described is $n\Phi(H,F)/(n-1)$.

\begin{theorem}[Bipartite packing]\label{thm:main}
Let $H,F$ have maximum degrees at most $d,D$, respectively, with $H$
bipartite. For each fixed real $a\ge4$, suppose
\begin{equation}\label{eq:maincondition}
 \lambda\le L-a\ell.
\end{equation}
Then for sufficiently large $m$,
\begin{equation}\label{eq:maincount}
 P(H,F)\ \ge\
 n!\exp\left(-\Phi(H,F)-O_a\left(
 n\,\frac{1+\lambda}{L^{a/2-2}\sqrt{\ell}}
 \right)\right).
\end{equation}
In particular $a=4$ suffices for existence and $a=6$ gives the
exponential cost $\Phi(H,F)+o(n)$ as an upper bound on
$\log(n!/P(H,F))$.
\end{theorem}

At $a=4$ the error may be larger than $n$, even though it is
$o(n\log m)$. At $a=6$ it is $O(n/\sqrt{\ell})$. The parameter $a$
can be increased to make the additive error smaller by powers of
$\log m$. We leave open the optimal coefficient of $\ell$ in
\eqref{eq:maincondition}.

\begin{corollary}[Spanning universality]\label{cor:host}
Fix $0<\varepsilon<1$. If $d$ and $n/d$ both tend to infinity, every
graph of order $n$ and minimum degree at least
\[
 n-1-(1-\varepsilon)\frac{n}{d}\log\min(d,n/d)
\]
contains every bipartite $H$ of order $n$ and maximum degree at most
$d$. The number of labelled embeddings is at least
$n!\exp(-e(H)D/n-o(n))$ with $D$ the integer part of the displayed
degree deficit from $n-1$.
\end{corollary}

\begin{proof}
Put $s=\min(d,n/d)$. For large $s$, $D\ge n/d$, hence $m\ge s$.
The function $x-6\log x$ increases eventually and
$(1-\varepsilon)\log s\le\log s-6\log\log s$ eventually.
Apply the theorem to the complement of the host and use $2e(F)\le nD$.
\end{proof}

\subsection{A typical first placement}

Fix a bipartition $X,Y$ of $H$, with $|Y|=N\ge n/2$. If we place
$X$ uniformly without replacement, we are left with an ordinary
matching problem on $N+N$ vertices. Write $Z$ for the unoccupied
vertices. For $i\in Y$ and $v\in Z$, join $i$ to $v$ if no neighbor
of $i$ has been placed at a neighbor of $v$. Since both $X$ and $Y$
are independent, any perfect matching in this last graph completes
the placement.

\begin{theorem}[Completions]\label{thm:typical}
Under the hypotheses of Theorem~\ref{thm:main} there is a constant
$c>0$ such that the following holds for a proportion at least
\[
 (1-o(1))\exp\{-4n\exp(-cL\ell)\}
\]
of all injections of $X$. The injection extends to at least
\[
 N!\exp\left(-\Phi(H,F)-
 O_a\left(n\,\frac{1+\lambda}{L^{a/2-2}\sqrt{\ell}}\right)\right)
\]
packing bijections. In particular this conclusion holds with probability
tending to one if $\log n=o(L\ell)$.
\end{theorem}

The growth condition in this last sentence does not enter
Theorem~\ref{thm:main}. An exponentially small fraction of first
placements can still be ample for the count. When applying a local
lemma it is therefore useful to keep the product lower bound on
success probability.

The random first stage has an obstruction of its own. We will give
families with $n$ polynomial in $m$, and
$\lambda=L-(2-\varepsilon)\ell+o(1)$ for fixed $0<\varepsilon<1$,
for which a random first placement almost surely fails in the limit.
These graphs admit explicit packings. Section~\ref{sec:coupon} gives
a more precise transition for disjoint stars against cliques.

\subsection{Where the degree product enters}

Set $R_i=N_H(i)$ and $C_v=N_F(v)$. In a random permutation of all
vertices, the event that $i$ can be sent to $v$ tests whether a
permutation matrix misses a rectangle of area $|R_i||C_v|$.
For $i$ and $v$ of maximum degrees the probability is about
$\exp(-\lambda)$. At the boundary in \eqref{eq:maincondition} this
can be as small as $L^a/m$. At the same time an isolated row of the
input graph passes every test. An estimate of the least candidate
degree alone therefore discards information needed for a count
depending on $e(H)e(F)$.

Scale the surviving entries instead by the reciprocal of their
approximate probabilities. The resulting row and column sums can be
controlled relative to a common value even for very irregular graphs.
The difficult issue is whether the normalized matrix sends some
almost constant fraction of one set into too small another set. In
matrix terms we need control away from the two constant vectors.
The correlation between two entries depends on overlap in the
\emph{two} input graphs. A high trace moment samples both overlaps
without choosing a test subset in advance.

\begin{example}[Identical neighborhoods]\label{ex:twins}
If $H$ contains a component $K_{d,d}$ and $F$ is a union of cliques
of size $D+1$, an entire group of $d$ rows has identical neighborhoods.
All unused columns within one clique also give the same candidate
set. A degree calculation based on independent trials at the scale
of individual cells would have the wrong effective sample size in
both directions. In the proof, identical labels and large
intersections are handled in the same step. Their multiplicity in a
trace term is paid for by the small probability of choosing labels
with this property.
\end{example}

\subsection{Three extensions}

The proof yields more than a count in an unweighted graph. We give
the full statement in Section~\ref{sec:boards}. The following guide
explains the roles of its three additional data sets.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item A potential match $(i,v)$ may exclude only some pairs of
$R_i\times C_v$. A bounded partition of each neighborhood allows
different conflicts for different pairs of colors. Only the
\emph{excluded} area enters the leading cost. The full rectangle is
used to control the dependence of the tests.
\item A nonnegative matrix prescribes relative preferences for the
image of each $i\in Y$. Its support can impose lists. When the
matrix has the correct margins and a fixed spectral gap, the cost
of respecting it is measured by relative entropy. This formulation
also makes it possible to count packings with extra statistics
in prescribed intervals.
\item A sparse family of additional forbidden assignments on $X$
can be excluded at the same time. In particular we obtain examples
with unbounded chromatic number where the coefficient of the
logarithm is unchanged. The internal restrictions must be sparse in
a quantitative sense relative to $m$.
\end{enumerate}

The proofs separate these extensions. The first requires a
multinomial conditioning estimate, the second changes the trace
calculation and the count, and the third changes only the small-event
conditioning. The common matching argument also gives a resilience
statement allowing deletions after the first injection is known.

\section{Relation to previous work}\label{sec:history}

\subsection{Existence and universal hosts}

The degree product in graph packing has a long history. The
Bollob\'as--Eldridge--Catlin conjecture \cite{BE,Catlin} asks for a
packing under
\[
 (\Delta(H)+1)(\Delta(F)+1)\le n+1.
\]
Sauer and Spencer \cite{SS} proved the classical sufficient condition
$2\Delta(H)\Delta(F)<n$. For perspective on the intervening
degree ranges see the work of Kaul, Kostochka and Yu \cite{KKY}
and the survey by Kierstead, Kostochka and Yu \cite{survey}.
The case of maximum degree two was settled by Aigner and Brandt
\cite{AB}. Csaba \cite{Csaba} treated bipartite guests of bounded
degree in large hosts. The requirement that $m$ tend to infinity in
this paper is important when making comparisons with fixed-degree
theorems.

In recent work Kim and Liu \cite{KL} obtained an asymptotic form
with a fixed proportional slack, while Lin and Yang \cite{LY}
treated a fixed bound on one maximum degree for sufficiently large
orders. A preprint by Wu and Peng \cite{WP} claims the full
Bollob\'as--Eldridge--Catlin inequality for all sufficiently large
orders. None of those results is used in this proof. Here we
place a structural condition on one graph and ask for a much larger
product and a count. Even a general existence theorem at product
$n$ would not by itself give such a count.

Complementing the second graph puts the problem in the language of
universality. A dense host should contain all spanning members of
a prescribed class. In bounded-degree results, an ordering or a
decomposition of the guest often supplies additional information.
For example, the bandwidth theorem of B\"ottcher, Schacht and
Taraz \cite{BST} makes use of small bandwidth. In
Corollary~\ref{cor:host} the degree grows, with no bandwidth
requirement, and the minimum degree approaches the order of the
host. This change of regime is essential.

\subsection{The logarithmic improvement}

Allen, B\"ottcher, Skokan and Sudakov \cite{ABSS} proved a
logarithmic improvement for bipartite guests. In their Theorem~1
the degree parameter lies between $2e^{1000}$ and $0.001n^{1/5}$
and a minimum degree of $(1-(\log d)/(500d))n$ suffices.
They also give examples showing the significance of the logarithmic
scale. Our division into a random injection and a final perfect
matching follows their approach. The issue we address is controlling
that second step when many row and column neighborhoods can be
repeated or almost repeated.

Kang, Kim and Zhang \cite{KKZ} prove that an absolute constant times
$n\log m$ suffices when one graph is bipartite. Their results apply
in much greater generality. In particular they treat bounds on
the fractional chromatic numbers of neighborhoods, which include
the triangle-free case. This is also related to the bounded
codegree perspective of Cames van Batenburg and Kang \cite{CK}.
Their work makes it important to distinguish a logarithmic-order
statement from a quantitative bound on the coefficient. The new
claims here concern the approach to coefficient one, the
distribution of completions and the exponential cost. We give no
general upper bound of one on the optimal existence coefficient,
even in the bipartite case.

For clarity, a bound using $\log d$ alone would have a problem if
$d$ were close to $n$. For example, the number of disjoint
neighborhoods of size $d$ in an $n$-point set cannot exceed $n/d$.
The smaller of the two degree bounds appears naturally when sampling
either rows or columns of a permutation. The theory below is
symmetric in the two neighborhood scales in its probabilistic
estimates, though the final matching always completes one specified
side of the guest.

\subsection{Lists, dependence and counting}

Gy\H ori, Kostochka, McConvey and Yager \cite{GKMY} study the list
version of packing by imposing additional forbidden pairs across the
two vertex sets. Our lists on the unplaced part can be dense in
both the allowed and forbidden directions. They are required to
support a prescribed matrix of weights. Restrictions on the placed
part have a different, sparse hypothesis. A list without an
available matching would clearly prevent any such generalization.

We use the negative dependency principle for canonical events in
injections of Lu and Sz\'ekely \cite{LS}. We include the short
conditioning proof so the reader can track the error for a
partial map whose size grows with $m$. For a constructive approach
to the permutation local lemma see Harris and Srinivasan \cite{HS}.
Our counting argument does not require an efficient implementation
of the conditioning. Its concentration input is the bounded-read
inequality, in the spirit of Gavinsky, Lovett, Saks and Srinivasan
\cite{GLSS}. Here we need a weighted version with additive error for
small means. We prove it from H\"older's inequality.

Two permanent bounds enter with opposite signs. Br\'egman's upper
bound \cite{Bregman,Radh} controls the probability that a permutation
misses a union of forbidden rectangles. The van der Waerden lower
bound of Egorychev and Falikman \cite{Egorychev,Falikman} controls the
number of completions. We use the capacity formulation of Gurvits
\cite{Gurvits}, with a direct derivation for matrices. For the wider
capacity formalism see Gurvits and Leake \cite{GL}. Entropy methods
in dense counting problems also appear in Cuckler and Kahn
\cite{CuK} and Kwan, Safavi and Wang \cite{KSW}. The final candidate
matrix in our problem may have density tending to zero. A main task
is to obtain a fractional matching with entries bounded by the
\emph{individual} compensated entries before invoking a permanent
inequality.

\subsection{Organization}

Sections~\ref{sec:boards} and \ref{sec:scales} give a single array
model and the estimates needed from a random permutation.
Sections~\ref{sec:concentration}--\ref{sec:restriction} construct the
conditional law and control its margins. Sections~\ref{sec:walk}
and \ref{sec:overlap} estimate a trace moment.
Sections~\ref{sec:flow} and \ref{sec:entropy} turn these estimates
into a count. The remaining sections derive consequences, give
examples testing the scales, and discuss the limits of the argument.

\section{An array of forbidden positions}\label{sec:boards}

Here and throughout, a board means a subset of the Cartesian
product of two finite sets. A permutation hits a cell $(x,w)$ of
a board when it sends $x$ to $w$. We distinguish the board on which
a permutation acts from the smaller matrix of candidates for a
completion.

\subsection{The input data}

Take a disjoint union $X\sqcup Y$ and a set $V$, both of cardinality
$n$. Put $N=|Y|\ge\rho n$ for some fixed $0<\rho<1$. We will choose
an injection $\pi:X\to V$ and complete it to a bijection by matching
$Y$ to $Z=V\setminus\pi(X)$. Fix also an integer $g\ge1$ and a
constant $A_0\ge1$. We impose the following incidence assumptions.

\begin{definition}[Neighborhoods and conflicts]\label{def:boards}
For each $i\in Y$ take a set $R_i\subseteq X$ of size at most $d$.
Each $x\in X$ lies in at most $d$ of the $R_i$.
For $v\in V$ take $C_v\subseteq V$ of size at most $D$, with each
$w\in V$ in at most $D$ of the $C_v$.

Partition each $R_i$ and each $C_v$ into at most $g$ classes,
allowing empty classes. For each $(i,v)$ take a board
\[
 \cB_{iv}\subseteq R_i\times C_v
\]
which is a union of products of these classes. The partition of
$R_i$ is independent of $v$ and that of $C_v$ is independent of
$i$. The choice of which products to use may depend on both indices.
Put $z_{iv}=|\cB_{iv}|/n$ and $z_*=\max_{i,v} z_{iv}$.
A completion is conflict-free when every match $(i,v)$ it uses has
$\pi$ avoiding $\cB_{iv}$.
\end{definition}

The full product $R_i\times C_v$ is the ordinary graph case. Taking
a subboard permits distinctions between edges with the same
endpoint. The quantity $\lambda$ controls the geometry of the
surrounding rectangles and $z_*$ controls the cost of a single
avoidance test. We will use
\begin{equation}\label{eq:twoscales}
 \lambda\le A_0 L,\qquad z_*\le L-a\ell,\qquad a\ge4.
\end{equation}
Thus even if $A_0$ is large the leading cost of the count will use
only forbidden pairs. The number $g$ of classes may be large but
is fixed as $m$ tends to infinity.

\begin{definition}[Preference matrix]\label{def:template}
Fix constants $B\ge1$ and $0<\kappa<1$. A preference matrix
$W=(w_{iv})$ on $Y\times V$ has entries in
$\{0\}\cup[B^{-1},B]$ and satisfies
\begin{align}
 \sum_v w_{iv}=n,\qquad \sum_i w_{iv}=N,\qquad
 \sigma_2(W/\sqrt{nN})\le1-\kappa. \label{eq:template}
\end{align}
Here $\sigma_2$ is the second singular value, taken to be zero
when the smaller dimension is one. A zero entry forbids the
corresponding match. The other weights will guide the count.
\end{definition}

The matrix of all ones satisfies these assumptions. We normalize
the constant singular direction by unit vectors. Indeed for any
real vector $y$ on $V$, applying Cauchy--Schwarz in each row gives
\[
 \sum_i\left(\sum_v w_{iv}y_v\right)^2
 \le n\sum_{i,v}w_{iv}y_v^2=nN\|y\|_2^2.
\]
The constant vector gives equality. In particular the restriction
on $\sigma_2$ in \eqref{eq:template} is meaningful for a
rectangular matrix as well as a square one.

The following input can be left empty. It will be used to forbid
collisions internal to $X$.
\begin{definition}[Initial exclusions]\label{def:init}
Let $\mathcal A$ be a finite collection of prescribed injective maps
from one or two specified points of $X$ to $V$. A placement must
avoid extending any of them. In the uniform permutation of
$X\sqcup Y$ onto $V$, write $p_J=1/(n)_{|J|}$ for the probability
of a prescription $J$, where $(n)_r=n(n-1)\cdots(n-r+1)$.
For every individual domain point and every individual image point
assume
\begin{equation}\label{eq:sparse}
 \sum_{J\in\mathcal A\text{ using the point}}p_J\le m^{-2}.
\end{equation}
The two sides are treated as disjoint copies, even if they use
common names.
\end{definition}

We call a bijection satisfying these initial exclusions, the
support condition on $W$ and all conflict tests admissible. We
may track a fixed finite list of functions $f:Y\times V\to[-1,1]$.
For such a function define the target
\[
 \overline f_W=\frac1{nN}\sum_{i,v}w_{iv}f(i,v).
\]
We stress that the functions are chosen before the random injection.
A list depending on the observed injection could select inaccessible
entries of the candidate matrix.

\subsection{The general statement}

Write $0\log0=0$, and for use on the zero entries put
$\log^* w=0$ if $w=0$, $\log^* w=\log w$ otherwise. Set
\begin{align}
 \Psi &=\frac1n\sum_{i,v}w_{iv}\bigl(z_{iv}+\log^* w_{iv}\bigr),
 & \xi&=L^{2-a/2}/\sqrt{\ell}.\label{eq:cost}
\end{align}
The second term in $\Psi$ is the sum over rows of the relative
entropy of the distribution $w_{iv}/n$ against the uniform law.
It is nonnegative by convexity. All constants in the general
statement may depend on $a,\rho,g,A_0,B,\kappa$ and the fixed
number of functions.

\begin{theorem}[Counting with conflicts and lists]\label{thm:boards}
Under Definitions~\ref{def:boards}--\ref{def:init} and
\eqref{eq:twoscales}, for sufficiently large $m$ there are at least
\begin{equation}\label{eq:generalcount}
 n!\exp\{-\Psi-O(n(1+z_*)\xi)\}
\end{equation}
admissible bijections $\sigma$ satisfying, simultaneously for all
the indicated functions,
\begin{equation}\label{eq:stats}
 \left|N^{-1}\sum_{i\in Y}f(i,\sigma(i))-\overline f_W\right|
 \le O(\xi).
\end{equation}
Moreover, for some constant $c>0$, a fraction at least
\begin{equation}\label{eq:fraction}
 (1-o(1))\exp\left(-4n e^{-cL\ell}
                 -4\sum_{J\in\mathcal A}p_J\right)
\end{equation}
of the initial injections respect the exclusions and have at least
the count in \eqref{eq:generalcount} with $n!$ replaced by $N!$
among their completions.
\end{theorem}

The case $a=4$ gives $\xi=1/\sqrt{\ell}$, already tending to zero.
For $a=6$ the error in the exponent of \eqref{eq:generalcount} is
$o(n)$ since $z_*\le L$. For fixed $a$ the error in
\eqref{eq:stats} always tends to zero. There is no claim here that
a uniformly random admissible bijection satisfies the displayed
statistics. We count a subcollection with that property.

\begin{proof}[Deduction of Theorems~\ref{thm:main} and \ref{thm:typical}]
Take $g=1$, $\rho=1/2$, $A_0=B=1$, empty $\mathcal A$, and the
full rectangles determined by the two graphs. Incidence bounds
follow by counting the neighbors of each vertex. For the matrix
of ones the second singular value in \eqref{eq:template} is zero.
There are no additional statistics. Then
\[
 \Psi=\frac1{n^2}\left(\sum_{i\in Y}|R_i|\right)
                   \left(\sum_{v\in V}|C_v|\right)
      =\frac{2e(H)e(F)}{n^2},
\]
using the bipartition in the first factor. The largest board area
divided by $n$ is at most $\lambda$. Substitution gives both
conclusions.
\end{proof}

\subsection{Examples of the input}

Suppose each edge of $H$ and $F$ has one of $g$ colors. A collision
might be forbidden only for a red edge against a red edge or a
blue edge against a blue edge. More generally, for each prospective
match of $i$ to $v$ a table on pairs of colors specifies which
pairs cause a conflict. Partition the neighbors by the color of
the incident edge. The board consists of the rectangles corresponding
to forbidden pairs. The discretization into colors is solely to
make it possible to estimate a row or column of the matrix by a
single random partition. The later trace calculation allows any
subsets of the rectangles.

As an example of preferences, let every row allow a proportion
$\alpha$ of the image set and let every column be allowed by a
proportion $\alpha$ of the rows. Put $w_{iv}=1/\alpha$ on the
allowed pairs. The list contribution becomes $N\log(1/\alpha)$.
If the scaled incidence matrix satisfies \eqref{eq:template}, one
recovers a factor $\alpha^N$ in the count. In
Section~\ref{sec:lists} we verify the gap explicitly for certain
families, and show why a margin hypothesis alone cannot give the
same conclusion.

An initial exclusion might forbid $x\mapsto w$. Others forbid
two matches $x\mapsto w$ and $x'\mapsto w'$ from occurring
together. Condition \eqref{eq:sparse} permits many exclusions when
$n$ is large relative to $m$. In particular they need not concern
a bounded set of exceptional vertices. The hypotheses are deliberately
different on the two parts. Allowing arbitrary dense lists on the
first part would change the law used to estimate the second part.

\section{Scales and the random candidate matrix}\label{sec:scales}

\subsection{Elementary comparisons}

Use the following parameters for the rest of the proof:
\begin{equation}\label{eq:params}
 K=\frac{m}{L^a},\qquad
 \eta=L^{1-a/2}\sqrt{\ell},\qquad
 k=\left\lceil\frac{2L}{\ell}\right\rceil.
\end{equation}
Then $e^{z_*}\le K$, $k\eta=O(\xi)=o(1)$ and
\begin{equation}\label{eq:scales}
 \frac M n\le\frac{A_0L}{m},\qquad
 n\ge\frac{m^2}{A_0L},\qquad
 \eta^2\frac{n}{MK}\ge\frac{L\ell}{A_0}.
\end{equation}
The last comparison explains the margin scale. We have chosen a
tolerance small compared with $1/k$ but large enough that the
probability of a failure involving the smaller neighborhood can
be made smaller than every fixed inverse power of $m$.

A second comparison, used when a test involves the larger
neighborhood, is
\begin{equation}\label{eq:scale2}
 \eta^2\frac{n}{mK}=\frac{n L^2\ell}{m^2}
 \gg \log n+\frac{n}{m^2}.
\end{equation}
Here and below $\gg$ in an asymptotic comparison means that the
ratio tends to infinity. Indeed $n/\log n$ is increasing for
$n>e$ and the minimum permitted $n$ in \eqref{eq:scales} gives
a ratio to $\log n$ bounded below by a constant times $\ell$.
This observation will allow a union bound over $n$ events even
after dividing by the probability of the conditioning event.
The same comparison holds with $K^2$ in place of $mK$ in the
denominator since $K\le m$.

\subsection{Candidate weights}

Let $\pi$ now denote a uniform full permutation, using only its
restriction to $X$ for the actual first placement. Set $Z=\pi(Y)$.
On $Y\times V$ put
\[
 B_{iv}=\ind\{\pi\text{ avoids }\cB_{iv}\},\qquad
 A_{iv}=w_{iv}e^{z_{iv}}B_{iv}.
\]
The normalized square matrix to be matched is
\[
 Q=N^{-1}A[Y,Z].
\]
It depends on the first injection, including the identities of its
unused points, but not on the permutation of those points induced
by $\pi|_Y$. We use $B$ for the fixed preference bound and
$B_{iv}$ for a binary entry.

Let $\mathcal F$ consist of the functions in the statement together
with the following three:
\[
 1,\qquad z_{iv}/(1+z_*),\qquad
 \log^* w_{iv}/(1+\log B).
\]
All have absolute value at most one. Write
$\mu_i(f)=n^{-1}\sum_v w_{iv} f(i,v)$. Thus
$\mu_i(1)=1$ and $N^{-1}\sum_i\mu_i(f)=\overline f_W$.
We seek an initial placement avoiding $\mathcal A$ on which
\begin{align}
 \left|\sum_{v\in Z}Q_{iv} f(i,v)-\mu_i(f)\right|
   &\le\eta &&(i\in Y,\ f\in\mathcal F),\label{eq:rows}\\
 \left|\sum_{i\in Y}Q_{iv}-1\right|
   &\le\eta &&(v\in Z),\label{eq:cols}\\
 \tr((QQ^{\mathsf T})^k)&\le3/2. \label{eq:trace}
\end{align}
We refer to these three conditions as the matrix estimates.

\subsection{Why take a growing power?}

Ignoring dependencies for a moment, a matrix with independent
entries of mean $1/N$ might be studied through a fixed number of
moments of its singular values. Here coincidences of a few
neighborhoods can contribute positive terms of size close to $m$
to a product of scaled indicators. Each time a neighborhood is
repeated we typically pay a probability of order at most $L/m$.
There is a special type of closed walk for which the number of
potential gains is one larger than the number of repetitions.
This occurs when its simple quotient is a tree. Such a quotient
needs at least $k-1$ identifications of the $2k$ positions.
The corresponding factorial saving in the probability of a forest
of identifications is the reason for the choice $k\asymp L/\ell$.

The other side of this choice is that a trace moment of order $k$
may only give a gap of order $1/k$ away from the constant direction.
Thus the error tolerated in the row and column sums has to be
$o(1/k)$. The parameters in \eqref{eq:params} satisfy both demands.
In particular the same tolerance would not suffice if the proof
required $k$ of order $L^2$ when $a=4$.

\subsection{Proof plan}

We first bound the probability of inaccurate sums by replacing
images of a small set by independent labels and conditioning on their
counts. The shorter side of the two incidence systems specifies
the local tests. We condition away those failures and the prescribed
exclusions by a permutation local lemma, with a uniform bound on
how much this can inflate a partial specification. The remaining
tests are rare enough for a direct union bound under the conditional
law.

The trace estimate is an expectation under that same conditional
law. A term of the expansion asks for one avoidance event on a
union of boards. Its probability has an upper bound in terms of
the area of the union. The only loss relative to the product of
the single-board estimates is the multiply covered area. We bound
that loss by a graph on the positions of the trace walk.

Finally the constant direction already accounts for $1-o(1)$ of
the trace. If the trace is at most $3/2$, the remaining directions
cannot carry all the mass across a nearly deficient cut. A
capacitated flow supplies a doubly stochastic matrix dominated
by a small multiple of $Q$. Its row marginals are close enough to
those of $Q$ for the desired statistics, and its permanent supplies
the count.

\section{Concentration with a prescribed histogram}\label{sec:concentration}

A row depends on the images of one neighborhood. Within the row,
all tests see the same placement of that neighborhood, so exposure
of individual candidate indicators as independent trials is
unavailable. We give the probability estimate in a separate
sampling model. This will permit use of the same proof in the
reverse orientation of the permutation.

\subsection{A bounded-read estimate}

Suppose $T_1,\ldots,T_b$ are measurable functions of independent
coordinates $\omega_1,\ldots,\omega_p$. Say that a coordinate is
read by $T_j$ if it belongs to the set of arguments allowed in that
function. It is harmless to declare that a function reads some
extra coordinates. No order of exposure is implicit in the
definition.

\begin{lemma}\label{lem:read}
Suppose each coordinate is read by at most $r$ functions,
$r\ge1$. Assume $0\le T_j\le K_0$ and
$\sum_j\Ex T_j\le C_0 n$ with $C_0\ge1$ and $K_0>0$. Then for
$0<t\le n$,
\[
 \Prb\left(\left|\sum_j(T_j-\Ex T_j)\right|\ge t\right)
 \le 2\exp\left(-\frac{t^2}{4C_0rnK_0}\right).
\]
\end{lemma}

\begin{proof}
For nonnegative functions $F_j$ with the same arguments,
\begin{equation}\label{eq:holder}
 \Ex\prod_jF_j\le\prod_j(\Ex F_j^r)^{1/r}.
\end{equation}
Integrate first with respect to the last coordinate, holding all
others fixed. Move outside this integral the factors that do not
use that coordinate. Apply H\"older's inequality with exponent
$r$ to the remaining factors and enough factors equal to one to
make exactly $r$. This replaces each affected function by the
$r$-th root of its conditional $r$-th moment. Its other arguments
are unchanged, so induction on the number of coordinates proves
\eqref{eq:holder}. The proof includes the case $r=1$.

For real $\theta$ use $F_j=\exp(\theta T_j)$. On $[0,K_0]$ the
graph of the exponential function with exponent $r\theta x$ lies
below the chord between its endpoints. Consequently
\[
 \Ex\exp(r\theta T_j)\le
 1+(\exp(r\theta K_0)-1)\Ex T_j/K_0 .
\]
Taking logarithms after \eqref{eq:holder} and subtracting the
linear term gives
\[
 \log\Ex\exp\left(\theta\sum_j(T_j-\Ex T_j)\right)
 \le \frac{e^u-1-u}{rK_0}\sum_j\Ex T_j,\qquad u=r\theta K_0 .
\]
For $|u|\le1$, $e^u-1-u\le u^2$ by the exponential series.
Choose $u=t/(2C_0 n)$ for the upper deviation and its negative
for the lower deviation. Exponential Markov inequalities give
the two terms of the stated bound.
\end{proof}

A useful feature of Lemma~\ref{lem:read} is the single factor
$K_0$ in the denominator. The variables we use are zero most of
the time when their largest possible values are large. Bounding
their second moments by the squares of their ranges loses a
factor comparable with $m$ in the most difficult applications.

\subsection{The sampling model}

Consider $n$ sites. There are $s_j$ objects of color $j$, for
$1\le j\le g$, and $s=\sum_j s_j\le s_0$. Place them uniformly
at distinct sites, recording only the resulting colors. The
remaining sites have color zero. We require
\[
 s_0 r\le A_0 nL,\qquad s_0\le M,\qquad r\le M .
\]
For each of at most $n$ tests indexed by $v$, take a set $C_v$
of at most $r$ sites, with every site in at most $r$ sets.
For $w\in C_v$ let $J_{vw}\subseteq\{1,\ldots,g\}$ be the colors
forbidden at that site by this test. Write
\[
 p_{vw}=\frac1n\sum_{j\in J_{vw}}s_j,\qquad
 z_v=\sum_{w\in C_v}p_{vw}.
\]
Let $I_v$ be the indicator that no forbidden color occurs on its
specified sites. In the applications $z_v\le z_*$, so $e^{z_v}\le K$.
The weights $u_v$ below are deterministic and may have either sign.

\begin{lemma}[Tests with given color counts]\label{lem:hist}
For any fixed $\epsilon>0$, if $|u_v|\le B$ and $e^{z_v}\le K$,
then for large $m$ the probability of
\[
 \left|\sum_v u_v(e^{z_v} I_v-1)\right|>\epsilon\eta n
\]
is at most
\begin{equation}\label{eq:histprob}
 C_g(s+1)^{g/2}\exp(-c_\epsilon \eta^2 n/(rK)).
\end{equation}
The same conclusion holds after fixing the position of one
specified object, retaining the original $z_v$ and weights.
Constants may also depend on the fixed model parameters.
\end{lemma}

\begin{proof}
First label every site independently with probabilities $s_j/n$
for the positive colors and $1-s/n$ for zero. In this product
space the mean of the compensated indicator satisfies
\begin{align*}
 \log\Ex(e^{z_v} I_v)
 &=\sum_{w\in C_v}(\log(1-p_{vw})+p_{vw}),\\
 \left|\log\Ex(e^{z_v} I_v)\right|
 &\le \frac{s/n}{1-s/n}\,z_v=O(L^2/m).
\end{align*}
Here $p_{vw}\le s/n\le A_0L/m$ and
$0\le-\log(1-x)-x\le x^2/(1-x)$.
Since $a$ is fixed, $L^2/m=o(\eta)$. Multiplying by the weights
and summing, the deterministic bias is $o(\eta n)$.

Separate positive and negative weights. For either sign apply
Lemma~\ref{lem:read} with range bound $BK$ and total mean at
most $2Bn$. The event of interest is contained in the union of
two deviations, each of size at least $\epsilon\eta n/4$ for
large $m$. In particular the mean of a signed row need not be
bounded away from zero.

We record the cost of prescribing the histogram. Put $s_0'=n-s$
and write $t_0=s_0'$, $t_j=s_j$ for $j>0$. The probability of the
target counts in the independent model is
\[
 \frac{n!}{\prod_{j=0}^g t_j!}\prod_{j=0}^g(t_j/n)^{t_j}.
\]
Terms with $t_j=0$ are interpreted as one. The elementary two-sided
Stirling bounds $c\sqrt{u+1}(u/e)^u\le u!\le
C\sqrt{u+1}(u/e)^u$, valid also at zero with that convention,
bound this probability below by
\[
 c_g\frac{\sqrt{n+1}}{\sqrt{n-s+1}\prod_{j=1}^g\sqrt{s_j+1}}
 \ \ge\ c_g(s+1)^{-g/2}.
\]
Conditioning on the counts gives precisely the uniform law in the
statement, since all assignments with these counts have equal
product probability. Dividing the deviation bound by this lower
bound proves \eqref{eq:histprob}, with constants adjusted.

For the last assertion suppose that an object of positive color
$j_0$ is fixed at $w_0$. Remove all tests whose sets contain
$w_0$. This removes at most $r$ tests, so their total possible
contribution in absolute value is at most
\[
 rB(K+1)=O(nL^{1-a})=o(\eta n).
\]
The equality uses $M/n\le A_0 L/m$ and
$L^{1-a}/\eta=L^{-a/2}/\sqrt{\ell}$. Use the independent model
on the remaining $n-1$ sites with one fewer object of color
$j_0$. For a retained test the probability at any site changes
by at most $1/(n-1)$, so the sum of changes is $O(r/n)$.
The old compensator still has log expectation $O(L^2/m)$ in
absolute value. The new histogram costs at most the same order
of probability factor. These estimates are uniform in the forced
point and color. If there are no positive-colored objects the
unconditioned test is deterministic.
\end{proof}

The last paragraph intentionally removes all affected tests at
once. Conditioning on a particular image without doing so could
make the avoidance probability of a test zero even if it had been
near one before conditioning. The loss of a bounded number of
weighted tests is negligible only by the relation between $r$,
$K$ and the chosen tolerance.

\subsection{Rows and columns before restriction}

For each $i\in Y$ require the full row tests
\begin{equation}\label{eq:fullrow}
 \left|\sum_{v\in V} A_{iv} f(i,v)-n\mu_i(f)\right|
 \le \rho\eta n/10 \quad (f\in\mathcal F).
\end{equation}
For each $v\in V$ require the full column test
\begin{equation}\label{eq:fullcol}
 \left|\sum_{i\in Y} A_{iv}-N\right|\le \rho\eta n/10.
\end{equation}
One row failure combines all its functions into a single event.

For the row tests fix $i$. Color the images of the members of
$R_i$ by their classes in its prescribed partition. The image
labeling has the law of Lemma~\ref{lem:hist} with $s_0=d$ and
$r=D$. For $w\in C_v$ forbid just those colors whose products
with the class of $w$ are selected in $\cB_{iv}$. The resulting
$z_v$ is $|\cB_{iv}|/n$ by summing over the sites $w$.
The deterministic weight is $w_{iv}f(i,v)$.

For the column tests fix $v$ and use $\pi^{-1}$. Label the members
of $C_v$ by their classes and inspect their preimages on
$X\sqcup Y$. The sets of sites being tested are $R_i$, indexed
by $i\in Y$. Sites in $Y$ are never queried. This time $s_0=D$,
$r=d$ and the weight is $w_{iv}$. The compensator is unchanged
by transposition. This is where the hypotheses on the number of
sets containing an individual point enter.

\begin{corollary}\label{cor:local}
Call rows local when $d=m$, and columns local when $D=m<d$.
For a constant $c>0$, put $\beta=\exp(-cL\ell)$. Each local
failure has probability at most $\beta$, even conditional on
the image of one of its sampled points in the appropriate
orientation. Every opposite failure has probability at most
\[
 C(n+1)^{g/2}\exp(-c'\,nL^2\ell/m^2).
\]
\end{corollary}
\begin{proof}
In a local test the sample size is at most $m$, and the read
parameter is $M$. The last inequality of \eqref{eq:scales}
dominates the logarithm of the histogram factor and the fixed
number of functions. For an opposite test use
\eqref{eq:scale2} and the bound $s\le n$.
\end{proof}

The choice of local side can therefore be made using the
\emph{upper bounds} in the hypotheses, even if individual
neighborhood sizes fluctuate widely. An empty sampled neighborhood
gives an automatically satisfied test and can be omitted.

\section{A conditional law on permutations}\label{sec:local}

For some values of $n$ a direct union bound on $n\beta$ is
useless. Conditioning on all successful local tests removes that
problem but introduces another. A bound on the conditional
probability of a rare trace term obtained by dividing by the
probability of all successes could exceed its true size by an
exponential factor. We need a bound whose exponent depends on
the number of assignments inspected by the term.

\subsection{Canonical events and forcing}

Orient the permutation so that a local test depends on the images
of specified domain points, using $\pi^{-1}$ for local columns.
A canonical event prescribes the values of a partial injection.
Its domain and image are subsets of opposite sides. It is convenient
to retain separate labels for different occurrences of an event in
a list. Join two events in the list if they share a domain point or
an image point. This includes compatible overlaps.

\begin{lemma}[Forcing a partial injection]\label{lem:force}
Let $J$ be any prescription and $\mathcal D$ a collection of
canonical events disjoint from $J$ on both sides. Given avoidance
of $\mathcal D$, when this event has positive probability, the
probability of $J$ is at most its ordinary probability.
\end{lemma}
\begin{proof}
Starting with a uniform permutation, enforce the pairs of $J$ in
any fixed order. To enforce $x\mapsto w$, swap the image of $x$
with the present occurrence of $w$. Previously fixed pairs remain
fixed. At each step, among the assignments of the remaining
unfixed points, the resulting law is uniform conditioned on the
new pair. Indeed every resulting assignment can be reversed by
choosing the former image of $x$ among all currently available
images, with one preimage per choice.

Any event in $\mathcal D$ that held before a step still holds
after the step. Neither $x$ nor the previous preimage of $w$ can
be among the prescribed points of such an occurring event.
Consequently avoidance of $\mathcal D$ under the final law has
probability at most its original probability. Bayes' rule gives
the stated inequality.
\end{proof}

This elementary coupling is the part of the injection local lemma
\cite{LS} needed here. In particular no independence is being
asserted for disjoint prescriptions. For two disjoint single pairs
their joint probability is $1/(n(n-1))$, larger than the product
of the separate probabilities.

\subsection{A quantitative version}

\begin{lemma}\label{lem:condition}
Let $\mathcal T$ be a finite list of canonical events on at most
$m$ pairs each, of ordinary probabilities $p_T$. Suppose the sum
of probabilities incident with any point on either side is at
most $\omega$, and $4m\omega\le1/2$.
Write $\good$ for avoidance of all events on the list. Then
\begin{align}
 \Prb(\good)&\ge\exp\left(-4\sum_{T\in\mathcal T}p_T\right),
 \label{eq:avoidall}\\
 \Prb(J\mid\good)&\le\Prb(J)\exp(8t\omega)\label{eq:localbound}
\end{align}
for any prescription $J$ of $t$ pairs. The list is assumed to
contain no empty prescription.
\end{lemma}

\begin{proof}
Put $x_T=2p_T\le2\omega$. For any event on the list the total
$x$-weight of its neighbors is at most $4m\omega$. Hence the
product of $1-x$ over any selection of those neighbors is at
least $1-\sum x\ge1/2$.

For each $T$, induction on $|\mathcal S|$ gives
\[
 \Prb(T\mid\text{avoid }\mathcal S)\le x_T
 \quad(\mathcal S\subseteq\mathcal T\setminus\{T\}).
\]
The assertion holds for an empty list. For each larger size,
positivity of the conditioning event follows by introducing its
last exclusion and using the assertion for smaller lists. Split
$\mathcal S$ into the nonneighbors $\mathcal D$ of $T$ and its
neighbors $\mathcal N$. Condition first on avoiding $\mathcal D$.
If there are no neighbors use Lemma~\ref{lem:force} alone. Otherwise
the conditional probability of avoiding $\mathcal N$ as well is
at least the product of $1-x$ over its members, by exposing them
one at a time and applying the induction hypothesis. Dividing
the upper bound $p_T$ from Lemma~\ref{lem:force} by that product
proves the assertion.

Apply the assertion successively to all exclusions and use
$\log(1-x)\ge-2x$ for $0\le x\le1/2$. This gives
\eqref{eq:avoidall}. For a prescription outside the list, split
the list into disjoint and incident events relative to that
prescription. The first group can only decrease its probability,
and the reciprocal product from the second group is at most
$\exp(2\sum x_T)\le\exp(8t\omega)$. A prescription itself on
the list has conditional probability zero, consistent with the
same upper bound.
\end{proof}

A disjoint union of prescriptions of size at most $t$ also
satisfies \eqref{eq:localbound}. This includes any event decided
by a deterministic procedure using at most $t$ revealed pairs on
every branch, in either orientation. A branch specifies a partial
bijection, and distinct terminal outcomes of the exploration
correspond to disjoint sets of permutations. Repeated queries of
the same pair do not increase the number of distinct pairs.

\subsection{Decomposing the local failures}

For each local test insert into $\mathcal T$ all complete
assignments of its sampled domain that cause it to fail. The
assignments for one test are disjoint. Add the members of
$\mathcal A$, transposed when necessary. The contribution of
local failures to the sum of probabilities in \eqref{eq:avoidall}
is at most $n\beta$. To control incidences, a specified domain
point occurs in at most $m$ sampled domains by the hypotheses on
$R_i$ or $C_v$. Thus its incident mass from those tests is at
most $m\beta$.

Fix instead an image point $w$. For one test with sampled domain
$S$, the incident mass is
\[
 \sum_{x\in S}\frac1n
 \Prb(\text{test fails}\mid x\mapsto w)\le m\beta/n.
\]
The equality before the bound follows because the preimage of $w$
is unique. Summing over the tests gives $m\beta$ again. By
\eqref{eq:sparse} we may therefore take
\[
 \omega=m\beta+m^{-2}.
\]
In particular $4m\omega=o(1)$ and $k(m+1)\omega=o(1)$.
The avoidance event $\good$ of Lemma~\ref{lem:condition} now
satisfies
\begin{align}
 \Prb(\good)&\ge
 \exp\left(-4n\beta-4\sum_{J\in\mathcal A}p_J\right),
 \label{eq:condprob}\\
 \Prb(E\mid\good)&\le(1+o(1))\Prb(E)\label{eq:localratio}
\end{align}
for every event $E$ determined by at most $k(m+1)$ pairs.
The error in \eqref{eq:localratio} is uniform in the event.
Since each member of $\mathcal A$ uses a domain point,
$\sum_{J\in\mathcal A}p_J\le n/m^2$.

The estimate \eqref{eq:localratio} is one-sided. This suffices for
terms in the trace expansion because every coefficient and
indicator in that expansion is nonnegative. Applying the same
argument directly to products of centered entries would introduce
signs, and an upper bound on positive events would then be
insufficient to justify the cancellation.

\section{Unused vertices and simultaneous margins}\label{sec:restriction}

It remains to restrict full rows from $V$ to $Z$. This step is
needed even if all the column tests have succeeded. The set $Z$
was produced by the same permutation as the row, and after
conditioning on $\good$ its distribution need not be uniform.
We make the comparison under the original law.

\begin{lemma}[Sampling the remaining columns]\label{lem:restrict}
For a fixed $i$ the probability that \eqref{eq:fullrow} holds but
some assertion in \eqref{eq:rows} fails for this $i$ is at most
\[
 C\exp(-c_3 n\eta^2/K^2)
\]
under the original law.
\end{lemma}
\begin{proof}
Condition only on the images of $R_i$, including the assignment of
individual points. Every number $A_{iv} f(i,v)$ is now known.
The set $Z$ is a uniform $N$-subset of the remaining $n-|R_i|$
sites. Removing the exposed sites changes the mean of a population
of numbers in $[-BK,BK]$ by at most
\[
 \frac{2BK |R_i|}{n}\le 2BA_0 L^{1-a}=o(\eta).
\]
Indeed the original mean is a convex combination of the means
on the removed and retained sets. The full row condition bounds
the discrepancy of the original mean from $\mu_i(f)$ by
$\rho\eta/10$. Thus the conditional mean of the sample average
is within $\eta/2$ of the target for large $m$.

Reveal the $N$ choices without replacement. Two possible next
choices can be coupled by transposing their names in the
remaining sample. The sample sums then differ by at most $2BK$,
so the conditional expectation martingale has increments bounded
by $2BK$. The martingale tail bound of Azuma \cite{Azuma} for
deviation $N\eta/2$ gives the result after summing over the
fixed number of functions. One may also use the sampling
inequalities of Hoeffding \cite{Hoeffding}.
\end{proof}

\begin{proposition}\label{prop:margins}
Given $\good$, all assertions of \eqref{eq:rows} and
\eqref{eq:cols} hold with probability tending to one.
\end{proposition}
\begin{proof}
Local tests hold by definition. Before conditioning, the union
of all opposite failures and all events of
Lemma~\ref{lem:restrict} has probability at most
\[
 Cn(n+1)^{g/2}e^{-c'nL^2\ell/m^2}
  +Cn e^{-c_3 n\eta^2/K^2}.
\]
By \eqref{eq:scale2} this is $o(\exp(-4n\beta-4n/m^2))$,
since $\beta=o(m^{-2})$. Division by \eqref{eq:condprob}
leaves $o(1)$. Outside this union, full columns satisfy
\eqref{eq:fullcol}, and division by $N\ge\rho n$ proves the
column assertion for every $v\in Z$. The full row tests and the
absence of a restriction failure give the desired row assertions.
\end{proof}

The two probability comparisons are used for different reasons.
The preceding division by $\Prb(\good)$ applies even if a rare
failure depends on all $n$ pairs. In contrast, a union of boards
in the trace argument may have ordinary probability much larger
than $\Prb(\good)$ when $n$ is large. There we use the much more
local comparison \eqref{eq:localratio}.

\section{A trace expansion on a permutation board}\label{sec:walk}

\subsection{A bound for a single union}

We give a permanent estimate keeping track of the number of affected
rows. A loss logarithmic in the order on every one of the $n$ rows
could spoil the estimate. Orienting the board appropriately makes
almost all rows cancel exactly.

\begin{lemma}[Br\'egman's inequality]\label{lem:breg}
Let $C$ be a square zero-one matrix with positive row sums $r_j$.
Then
\[
 \per C\le\prod_j(r_j!)^{1/r_j}.
\]
\end{lemma}
\begin{proof}
We recall the entropy proof \cite{Radh}. If the permanent is
positive, take a uniform supported permutation $\sigma$ and an
independent uniform ordering of the rows. Its entropy conditional
on the order is $\log\per C$. Reveal the matched columns in that
order. By the entropy chain rule, each row contributes at most the
expected log number of its still available columns. Indeed, given
the earlier choices, the entropy of a distribution on $r$ choices
is at most $\log r$ by concavity of the logarithm.

Fix the whole permutation and consider only the independent order.
The $r_j$ rows matched to the allowed columns of row $j$ include
$j$ itself. Its relative position among these rows is uniform.
The number of available allowed columns when row $j$ is reached is
therefore uniform on $1,\ldots,r_j$. Its expected logarithm is
$\log(r_j!)/r_j$. Summing and exponentiating proves the inequality.
\end{proof}

\begin{lemma}[Sparse part of a forbidden board]\label{lem:avoid}
Let $\mathcal U$ be a union of at most $2k$ boards taken from
$k$ row labels and $k$ column labels in Definition~\ref{def:boards}.
Let $V_0$ be a set of $b\le k$ columns of $V$. In the ordinary
permutation law,
\[
 \Prb(\pi\text{ avoids }\mathcal U,\ V_0\subseteq Z)
 \le (N/n)^b\exp(-|\mathcal U|/n+o(1)).
\]
The error is uniform over the choices.
\end{lemma}
\begin{proof}
Membership of the $b$ distinct labels in $Z$ has probability
$(N)_b/(n)_b\le(N/n)^b$. Fix their preimages in $Y$. The removed
domain points belong to none of the $R_i$. Each of the removed
columns loses at most $kd$ forbidden cells, so at least
$|\mathcal U|-k^2d$ forbidden cells remain. The latter loss is
$o(n)$ by \eqref{eq:scales}.

Write $n'=n-b$. The remaining permutation is uniform between sets
of order $n'$. If $d\le D$ use rows indexed by domain points.
Otherwise transpose the board. In this orientation at most $km$
rows have forbidden cells and each such row has at most $kM$
of them. Write $f_j$ for those counts. In particular $kM=o(n)$,
so $n'-f_j\ge n'/2$ eventually.
By Lemma~\ref{lem:breg} the log of the conditional avoidance
probability is bounded above by
\begin{align*}
 &\sum_j\left(\frac{\log((n'-f_j)!)}{n'-f_j}
                        -\frac{\log(n'!)}{n'}\right)\\
 &\qquad\le \sum_{j:f_j>0}\log(1-f_j/n')
                 +O(km\log n/n)\\
 &\qquad\le -\frac{|\mathcal U|}{n}
                 +O(k^2d/n+km\log n/n).
\end{align*}
The first inequality uses Stirling's formula only for affected
rows. The last uses $\log(1-t)\le-t$, the bound on the lost
cells, and $n'\le n$. Both errors tend to zero, the second since
$\log n/n$ decreases on the range $n\ge m^2/(A_0 L)$. Finally
average over the prescribed preimages.
\end{proof}

The estimate is uniform even if some of the selected boards are
empty. In particular if a column belongs to a test neighborhood
of another selected column, its deletion has already been allowed
for in the term $k^2d$. The inequality does not use independence
between avoidance and membership in the unused set.

\subsection{Labeled walks}

Form a bipartite cycle on positions $I_1,\ldots,I_k$ and
$V_1,\ldots,V_k$ with $V_j$ adjacent to $I_j,I_{j+1}$, where
$I_{k+1}=I_1$. Label row positions by elements of $Y$ and
column positions by elements of $V$. The same label may occur
at many positions. For a labeling $\mathcal L$ use the following
notation:
\begin{align*}
 S(\mathcal L)&=\sum_{iv\text{ along the walk}}|\cB_{iv}|,\\
 U(\mathcal L)&=\left|\bigcup_{iv\text{ along the walk}}\cB_{iv}\right|,\\
 W(\mathcal L)&=\prod_{iv\text{ along the walk}}w_{iv}.
\end{align*}
Sums and products count all $2k$ incidences with multiplicity.
Let $b(\mathcal L)$ be the number of distinct column labels.
The basic loss is
\[
 \Delta(\mathcal L)=\bigl(S(\mathcal L)-U(\mathcal L)\bigr)/n.
\]
A cell occurring in $j\ge1$ boards contributes $(j-1)/n$.

\begin{proposition}[Comparison with independent labels]\label{prop:label}
Let $\Ex_{\mathcal L}$ mean expectation under independent uniform
choices at every position of the cycle, on $Y$ or $V$ according
to its side. Then
\begin{align}
 &\Ex[\tr((QQ^{\mathsf T})^k)\mid\good]\notag\\
 &\qquad\le(1+o(1))\Ex_{\mathcal L}
 \left[W(\mathcal L)(n/N)^{k-b(\mathcal L)}
                  e^{\Delta(\mathcal L)}\right].\label{eq:label}
\end{align}
\end{proposition}
\begin{proof}
Expand the trace using the indicated cycle. A fixed labeling
contributes $N^{-2k}W(\mathcal L)e^{S(\mathcal L)/n}$ times
the conditional probability of avoiding the union and having
all the column labels in $Z$.

If $m=d$, reveal the images of the at most $km$ points in
the selected row neighborhoods and also reveal the preimages
of the at most $k$ column labels. For $m=D<d$, reveal the
preimages of the selected column neighborhoods and of the column
labels. Either procedure decides the event with at most $k(m+1)$
pairs. The conditional probability is thus at most $1+o(1)$
times its ordinary value by \eqref{eq:localratio}. Apply
Lemma~\ref{lem:avoid} to the latter. There are $N^k n^k$
labelings, so the normalization after replacing the sum by
an expectation is
\[
 N^{-2k}N^k n^k (N/n)^b=(n/N)^{k-b}.
\]
All errors multiply nonnegative summands and are uniform.
\end{proof}

There are two probability spaces here. The labeling space
in \eqref{eq:label} has independent coordinates. The conditioned
permutation space usually has very strong dependencies. Passing
from one to the other uses an upper bound on the probability
of one event per labeling, rather than an assertion that the
collection of candidate entries has a product distribution.

\subsection{Integrating preference weights}

For independent uniform labels with no restrictions,
\begin{equation}\label{eq:templatewalk}
 \Ex_{\mathcal L} W(\mathcal L)=
 \tr\left((WW^{\mathsf T}/(nN))^k\right)=1+o(1).
\end{equation}
Indeed the first squared singular value is one, the others are
at most $(1-\kappa)^2$, and the sum of all squared singular
values is at most $B^2$ by the bound on the entries. Hence the
excess over one is at most $B^2(1-\kappa)^{2k-2}$.

We will also need a version with some of the labels fixed. This
prevents a factor $B^{2k}$ from overwhelming the cost of a
single identification.

\begin{lemma}[Marked positions]\label{lem:marked}
Fix arbitrary labels at $p\ge1$ positions. Under independent
uniform labels on the remaining positions,
$\Ex_{\mathcal L} W(\mathcal L)\le B^p$. In particular for any
event $E$ depending only on the marked labels,
\[
 \Ex_{\mathcal L}[\ind_E W(\mathcal L)]\le B^p\Prb_{\mathcal L}(E).
\]
\end{lemma}
\begin{proof}
Split the cycle at marked positions into $p$ paths. With just
one mark there is a single path returning to it. On each path
bound its last edge by $B$. The remaining product, averaged over
the internal labels starting at the free end, has mean one by
the two margin identities in \eqref{eq:template}. For paths of
one edge the remaining product is empty. The paths have disjoint
internal positions. Multiply the bounds and then integrate over
the marked labels.
\end{proof}

\section{Two scales of neighborhood overlap}\label{sec:overlap}

We bound \eqref{eq:label}. The argument treats the cycle as a
walk on a quotient graph, with vertices obtained by grouping
positions whose labels have close neighborhoods in a specified
sense. Positions on opposite sides are never grouped together.
All the combinatorial definitions in this section concern the
independent label space.

\subsection{Two graphs on the positions}

For two row positions with labels $i,j$ define their overlap to
be $|R_i\cap R_j|/d$. For column positions use $|C_v\cap C_w|/D$.
Fix
\[
 \alpha=\frac{1}{100 A_0 k},\qquad
 \alpha_0=L^{-3}.
\]
For large $m$ we have $\alpha_0<\alpha$. Two positions on the same
side are joined at a threshold if they have equal labels or
overlap strictly greater than the threshold. The equality clause
is important for repeated labels of small degree.

Call joins at threshold $\alpha$ strong. Let $\mathcal P$ be
the partition of all $2k$ positions into connected components of
strong joins. Add the joins at threshold $\alpha_0$ and denote
the resulting component partition by $\mathcal P_0$.
Define $r,u$ by
\[
 |\mathcal P|=2k-r,\qquad |\mathcal P_0|=2k-r-u.
\]
Thus a forest of $r$ strong joins spans the strong components,
and it extends to a forest spanning the larger components by
adding $u$ further joins. These additional joins will be called
weak joins. In particular $k-b(\mathcal L)\le r$ since equal
column labels lie in the same strong component.

\begin{lemma}[Weighted forest estimate]\label{lem:forest}
There is a constant $C$ such that for integers $j,v\ge0$ with
$j+v>0$,
\begin{align}
 &\Ex_{\mathcal L}\big[W(\mathcal L)
             \ind_{\{r=j,\ u=v\}}\big]\notag\\
 &\hspace{10mm}\le
 \frac1{j!}\left(\frac{C k^3 L}{m}\right)^j
 \frac1{v!}\left(\frac{C k^2 L^4}{m}\right)^v .
 \label{eq:forest}
\end{align}
\end{lemma}

\begin{proof}
Given one row label $i$, the sum of its intersection sizes with
all possible next row labels is
\[
 \sum_{j'\in Y}|R_i\cap R_{j'}|
 =\sum_{x\in R_i}|\{j':x\in R_{j'}\}|\le d^2.
\]
Hence at threshold $\theta$ the number of possible joined labels
is at most $1+d/\theta$, the one allowing equality. On the
column side the same argument gives $1+D/\theta$. Division by
$N$ or $n$ and use of \eqref{eq:scales} bounds the probability
for a new label by $C_1 kL/m$ for strong joins and $C_1L^4/m$
for joins at the lower threshold. These bounds hold for every
parent label. For a fixed forest, expose one root per component,
then children after parents. The probability that all its indicated
joins occur is at most the product of the corresponding bounds.
This calculation ignores nonjoins, which is valid for an upper
bound.

There are at most $2k^2$ possible pairs of positions. The number
of ways to specify the two sets of forest edges is at most
\[
 \binom{2k^2}{j}\binom{2k^2}{v}
 \le (2k^2)^{j+v}/(j!v!).
\]
Only selections forming a forest need be considered. Each has
at most $2(j+v)$ marked positions incident with its edges. Its
join tests depend only on those positions. Apply
Lemma~\ref{lem:marked} with the event of the indicated joins,
and sum over all choices, absorbing $B^{2(j+v)}$ into the
constant. The existence of a suitable forest follows by first
choosing trees in the strong components and then trees on the
contracted components inside each larger component.
\end{proof}

The factorial in \eqref{eq:forest} results from recording sets of
edges and then choosing an exposure order for each set. Counting
all exposure orders separately would lose the saving when $r$
is of order $k$.

\subsection{The connected quotient}

Collapse each class of $\mathcal P$ in the original cycle, and
retain one incidence for each distinct pair of classes. The
result is a connected simple bipartite graph $J$. Write $q$ for
the number of discarded incidences, so
\[
 |V(J)|=2k-r,\qquad |E(J)|=2k-q.
\]
Connectedness gives $q\le r+1$. If equality holds, $J$ is a
tree. Each edge of a tree separates it into two pieces. The
projected closed walk uses this edge in both directions, since it
uses every retained edge and returns to its initial point. Thus
$|E(J)|\le k$. We conclude
\begin{equation}\label{eq:tree}
 q\le r+\ind_{\{r\ge k-1\}} .
\end{equation}
For instance, if every column position has the same label and
there are no row joins, $J$ is a star on $k+1$ vertices.
Then $r=k-1$ and $q=k$. Omitting the extra unit in
\eqref{eq:tree} would fail even in this simple example.

\subsection{Loss among surviving incidences}

The discarded incidences contribute at most $qz_*$ to the
normalized loss. Indeed the union of all boards contains the
union of the retained boards. For the retained boards we bound
the loss by the sum of all pairwise intersection sizes divided
by $n$. This follows from $b-1\le\binom b2$ for every positive
multiplicity $b$.

\begin{lemma}[Overlap loss]\label{lem:overloss}
Uniformly over labelings,
\begin{equation}\label{eq:lossbound}
 \Delta(\mathcal L)\le qz_*+\tfrac14 uL+o(1).
\end{equation}
\end{lemma}
\begin{proof}
For two distinct retained incidences, the corresponding edges of
$J$ differ on at least one side. Whenever the endpoints on a side
differ, the overlap of the original labels on that side is at most
$\alpha$. This holds even though representatives of incident edges
of $J$ need not use the same label at a common vertex of $J$.

If on a differing side the two positions are also in different
classes of $\mathcal P_0$, their overlap is at most $\alpha_0$.
Their normalized board intersection is at most
$\lambda\alpha_0$, using the other overlap bound of one. The
sum over all such pairs is at most $2k^2 A_0 L\alpha_0=o(1)$.
The remaining pairs differ only on sides where distinct strong
classes have been merged by weak joins.

For two edges with a common column vertex of $J$, fix the
first edge. Its row vertex has at most $u$ other strong classes
in the same enlarged class, since merging $b$ strong classes
requires $b-1$ additional forest edges. For each such row
vertex there is at most one edge to the given column vertex.
Hence there are at most $2ku$ ordered choices of this kind.
The same bound holds with the sides interchanged. Each
normalized intersection is at most $\lambda\alpha$. The total
from these two cases is at most $4ku A_0 L\alpha$.

For edges differing on both sides, the normalized intersection
is at most $\lambda\alpha^2$ by containment in rectangles.
There are at most $2k^2$ unordered pairs in all. If $u=0$ no
such pair remains after the $\alpha_0$ case. If $u\ge1$, their
total is at most $2k^2 A_0 L\alpha^2\le uL/5000$.
Adding these estimates and the discarded areas proves
\eqref{eq:lossbound}.
\end{proof}

The second scale is useful here. If the only threshold had been
$1/(100A_0 k)$, the sum over many pairs of small intersections
could have grown with $L$. At the much smaller threshold $L^{-3}$
the total from independent components is negligible, but treating
every join at that threshold as a full identification would be too
expensive. The intermediate joins cost only a fraction of a
logarithm each, even when their connected components contain
many strong classes.

\subsection{Summing the expansion}

\begin{theorem}[Trace estimate]\label{thm:trace}
For the conditional law of Section~\ref{sec:local},
\[
 \Ex[\tr((QQ^{\mathsf T})^k)\mid\good]\le1+o(1).
\]
\end{theorem}
\begin{proof}
When $r=u=0$, \eqref{eq:tree} gives $q=0$ for $k\ge2$
and all column labels are distinct. Bound this part of the
expectation in \eqref{eq:label} by $(1+o(1))\Ex_{\mathcal L}W(\mathcal L)$
using Lemma~\ref{lem:overloss}. This is at most $1+o(1)$ by
\eqref{eq:templatewalk}.

For the other terms, $(n/N)^{k-b}\le\rho^{-r}$. By
\eqref{eq:tree} the exponential of the discarded loss is at most
$K^r$ times an extra factor $K$ if $r\ge k-1$.
Apply \eqref{eq:forest} and \eqref{eq:lossbound}. After increasing
a fixed constant, write
\[
 x=C k^3 L K/m,\qquad y=C k^2 L^4 m^{-3/4}.
\]
The total from nonzero $(r,u)$ is at most
\begin{equation}\label{eq:series}
 (1+o(1))\left(e^{x+y}-1+
       K e^y\sum_{r\ge k-1}\frac{x^r}{r!}\right).
\end{equation}
For $a\ge4$ we have $x=O(L^{4-a}/\ell^3)=o(1)$, and $y=o(1)$.
The extra tail is bounded by $2m/(k-1)!$ for large $m$.
Indeed $x\le1$, and the successive ratios in the tail are at
most $1/k$. Now
\[
 \log((k-1)!)=(k-1)\log(k-1)-O(k)=(2+o(1))L.
\]
This proves that \eqref{eq:series} tends to zero. Use
Proposition~\ref{prop:label} to conclude.
\end{proof}

\begin{corollary}\label{cor:good}
The three matrix estimates hold together for a fraction of first
placements at least \eqref{eq:fraction}, with all initial exclusions
respected.
\end{corollary}
\begin{proof}
On the margin event, for unit constant vectors $u_0,v_0$ on the
two sides, $u_0^{\mathsf T}Qv_0\ge1-\eta$. The trace is at least
the largest singular value to the power $2k$, hence at least
$(1-\eta)^{2k}=1-o(1)$ on this event. Its conditional probability
tends to one by Proposition~\ref{prop:margins}. Thus any conditional
probability bounded away from zero of a trace above $3/2$ would
force the expectation to exceed $1+o(1)$. More precisely,
subtract $(1-\eta)^{2k}$ times the indicator of the margin event
from the trace. The result is nonnegative and has conditional
expectation $o(1)$, so the probability that it exceeds $1/2$
is $o(1)$. Multiply by \eqref{eq:condprob}. The resulting properties
depend only on the injection on $X$, and the uniform permutation
induces the uniform injection there.
\end{proof}

\section{Fractional matchings with entrywise bounds}\label{sec:flow}

We now work deterministically with a nonnegative $N$ by $N$ matrix
$Q$ satisfying \eqref{eq:rows}--\eqref{eq:trace}. The rows and
columns have different index sets. We use $u_0$ and $v_0$ for the
unit constant vectors on the respective sides. For sets $U$ of
rows and $W'$ of columns write $Q(U,W')$ for their entry sum.
Our use of the moment bound requires no assertion that the
constant vectors are singular vectors of $Q$.

\subsection{A bound on centered vectors}

\begin{lemma}\label{lem:center}
Let $x,y$ be unit vectors on the two sides with
$x\perp u_0$, $y\perp v_0$. For large $m$,
\begin{equation}\label{eq:center}
 |x^{\mathsf T}Qy|\le1-\gamma,\qquad
 \gamma=\frac1{10k}.
\end{equation}
\end{lemma}
\begin{proof}
For any unit vector $z$ on the row side, expansion in an
orthonormal eigenbasis and Jensen's inequality for the $k$-th
power on $[0,\infty)$ give
\[
 z^{\mathsf T}(QQ^{\mathsf T})^kz
 \ \ge\ (z^{\mathsf T}QQ^{\mathsf T}z)^k
 =\|Q^{\mathsf T}z\|_2^{2k}.
\]
Include $u_0,x$ in one orthonormal basis. The other diagonal
contributions to the trace in this basis are nonnegative, so
\[
 3/2\ge |u_0^{\mathsf T}Qv_0|^{2k}
                      + |x^{\mathsf T}Qy|^{2k}.
\]
The first term is at least $(1-\eta)^{2k}$. Since $k\eta=o(1)$,
the sum of this lower bound and $(1-1/(10k))^{2k}$ tends to
$1+e^{-1/5}>3/2$. This proves the asserted uniform inequality.
\end{proof}

The test only requires orthogonality on the row side in this
argument. We will use both centered indicators because centering
the column vector as well makes its norm small for a nearly full
set of columns.

\subsection{All cuts at once}

\begin{proposition}[Capacity across a cut]\label{prop:cut}
Let $P$ be a nonnegative square matrix with row and column sums
within $\epsilon$ of one and
$|x^{\mathsf T}Py|\le1-\gamma$ on unit centered vectors on the
two sides. Suppose $0<\gamma<1$ and $0\le\epsilon<\gamma/8$.
With $\delta=8\epsilon/\gamma$, there exists a doubly stochastic
matrix $T$ satisfying
\[
 (1-\delta)T_{iv}\le P_{iv}\qquad\text{for all }i,v.
\]
\end{proposition}

\begin{proof}
Take row and column sets $U,W'$ of sizes $pN,qN$, respectively,
and write $t=p+q-1$. Only $t>0$ needs attention. Center the
indicators by subtracting $p$ and $q$ at each coordinate. Their
norms are $\sqrt{Np(1-p)}$ and $\sqrt{Nq(1-q)}$.
Expanding the bilinear form of the centered indicators yields
\begin{align}
 P(U,W')/N
 &\ge (1-3\epsilon)pq
           -(1-\gamma)\sqrt{p(1-p)q(1-q)} \notag\\
 &\ge (\gamma-3\epsilon)pq .\label{eq:smallcut}
\end{align}
For the first inequality the two one-sided sums contribute
at least $2(1-\epsilon)pq$, and the subtracted total contributes
at worst $-(1+\epsilon)pq$. A zero centered indicator causes
no difficulty. The second inequality uses
$(1-p)(1-q)\le pq$.

If $t\le\gamma pq/2$, \eqref{eq:smallcut} is at least $t$.
For the remaining cuts, use the margin estimates differently.
Subtracting the total weight in columns outside $W'$ from that
in $U$ gives
\[
 P(U,W')/N\ge (1-\epsilon)p-(1+\epsilon)(1-q)
                \ge t-2\epsilon p.
\]
The transpose gives $t-2\epsilon q$. Since $\max(p,q)\ge1/2$,
we obtain
\begin{equation}\label{eq:largecut}
 P(U,W')/N\ge t-4\epsilon pq\ge(1-\delta)t,
\end{equation}
where the last inequality uses $t>\gamma pq/2$. Thus the
positive deficiency of every cut is covered at scale $1-\delta$.

Connect a source to every row and every column to a sink with
unit capacities. Use capacities $P_{iv}/(1-\delta)$ on the
directed edges from rows to columns. A cut with $U$ on the source
side among rows and $W'$ on the sink side among columns has capacity
\[
 2N-|U|-|W'|+P(U,W')/(1-\delta).
\]
For $t\le0$ this is already at least $N$, and otherwise the two
bounds above give the same conclusion. The max-flow min-cut
theorem \cite{FF} supplies a flow of value $N$. Its middle flows
give the required matrix.
\end{proof}

There is a reason for switching estimates in this proof. The square
root in \eqref{eq:smallcut} can be much larger than $(1-p)(1-q)$.
For example let $p=q$ tend to one. The root is $p(1-p)$ while
$(1-p)(1-q)$ is quadratic in $1-p$. A uniform attempt to replace
the root by the latter quantity in a lower estimate gives the
wrong direction. The bound \eqref{eq:largecut} uses only the
margins and applies precisely where the spectral estimate would
lose too much.

\begin{corollary}\label{cor:t}
For every initial placement satisfying the matrix estimates there
is a doubly stochastic matrix $T$ supported on the allowed
candidates such that, with $\delta=80k\eta=O(\xi)$,
\begin{align}
 (1-\delta)T_{iv}&\le Q_{iv},&
 \max_{i,v} T_{iv}&\le 2BK/N,\label{eq:tentry}\\
 \sum_{v\in Z}|T_{iv}-Q_{iv}|&\le2\delta+\eta
                              &&(i\in Y).\label{eq:trow}
\end{align}
The analogous bound holds in each column. For every
$f\in\mathcal F$,
\begin{equation}\label{eq:tmarg}
 \left|\frac1N\sum_{i,v}T_{iv}f(i,v)-\overline f_W\right|
 \le2\delta+2\eta.
\end{equation}
\end{corollary}
\begin{proof}
Use Lemma~\ref{lem:center} and Proposition~\ref{prop:cut} with
$\epsilon=\eta$. We have $\eta/\gamma=o(1)$. The excess
$Q-(1-\delta)T$ is nonnegative with each row and column sum
at most $\eta+\delta$. The difference between $(1-\delta)T$
and $T$ has absolute row and column sums $\delta$. This proves
\eqref{eq:trow}. Combine it with \eqref{eq:rows} and average
over the rows.
\end{proof}

The positive support of a doubly stochastic matrix satisfies Hall's
condition \cite{Hall}, since a set of rows sends its entire mass
into columns of capacity one. This already proves the existence
part of the argument. For the count we need the upper bound on
each individual entry in \eqref{eq:tentry}, including the
factor $w_{iv}e^{z_{iv}}$ within $Q_{iv}$.

\subsection{Persistence after deleting candidates}

Here is a useful deterministic strengthening. The deletions
described below may depend on the realized candidate matrix.
One can impose additional constraints on a successful first
placement after examining it.

\begin{proposition}\label{prop:delete}
If $0\le P\le Q$ and the sums of $Q-P$ in every row and every
column are at most $b_0$, with $b_0+\eta\le\gamma/32$, there
is a doubly stochastic matrix supported on $P$ dominated
entrywise by
\[
 P/(1-\delta'),\qquad \delta'=16(\eta+b_0)/\gamma.
\]
Its row and column distances from $Q$ in the sum of absolute
values are at most $2\delta'+\eta$.
\end{proposition}
\begin{proof}
For $E=Q-P$ the operator norm is at most $b_0$. Indeed for
unit vectors $x,y$,
\[
 |x^{\mathsf T}Ey|\le\sum_{i,v}E_{iv}|x_i y_v|
 \le\left(\sum_{i,v}E_{iv}x_i^2\right)^{1/2}
     \left(\sum_{i,v}E_{iv}y_v^2\right)^{1/2}\le b_0.
\]
The centered estimate thus holds with gap at least $\gamma/2$
on $P$. The margin tolerance becomes $\eta+b_0$. Use
Proposition~\ref{prop:cut}, and for the distance apply the
nonnegative excess argument directly to $Q-(1-\delta')T$.
\end{proof}

For instance, erasing at most $\lfloor b_0 N/(BK)\rfloor$
candidate cells in each row and column satisfies the hypothesis.
In the graph case and at the boundary $a=4$ this permits the
removal of a growing number of candidates at every vertex.
The restriction applies to the graph on unused vertices after
the first placement. It is different from deleting edges of the
host before any placement is chosen.

\section{Permanents and statistics of completions}\label{sec:entropy}

This section proves the counting assertion. We include the matrix
bounds used in the proof to distinguish the weights of individual
matchings from their number. The lower bound on permanent is a
classical theorem. The low maximum entry of the stochastic matrix
will give an upper bound sufficiently close on the exponential scale
to preserve finitely many empirical statistics.

\subsection{A capacity proof of the permanent lower bound}

For a homogeneous polynomial $p$ of degree $r$ in $r$ variables
with nonnegative coefficients put
\[
 \operatorname{cap}(p)=\inf_{x_i>0}
        \frac{p(x_1,\ldots,x_r)}{x_1\cdots x_r}.
\]
A real polynomial is stable if it is nonzero whenever every
coordinate has strictly positive imaginary part. We use the
elementary preservation of stability under differentiation and
specialization at a real point, allowing an identically zero
result. We give details to specify the possible degree drops.

\begin{lemma}\label{lem:stable}
Let $p$ be real stable. Specializing one variable at a real
value or differentiating with respect to a variable preserves
stability or gives zero. If the other arguments are positive
real numbers and $p$ has nonnegative coefficients, a nonzero
univariate specialization has all roots real and nonpositive.
\end{lemma}
\begin{proof}
A locally uniform limit of nonvanishing holomorphic functions
on a product of open upper half-planes is either nonvanishing
or identically zero. Indeed if the limit vanished at a point
and were nonzero at another, restrict to the complex line through
the points. The inverse image of the domain on this line is
convex, and the univariate Hurwitz theorem gives a contradiction.
Real specialization follows by approaching from above.

For differentiation take the degree $b$ in the selected variable.
The leading coefficient, as a polynomial of the other variables,
is the limit of the polynomials obtained by setting this variable
to $it$ and dividing by $(it)^b$, as $t\to+\infty$. It is not
identically zero and hence never vanishes in the indicated domain.
Thus if $b>0$ every such univariate polynomial has degree $b$,
with all roots outside the open upper half-plane. At a point
in that half-plane its logarithmic derivative is a sum of
reciprocals of differences from the roots, each of strictly
negative imaginary part. The derivative cannot vanish. If $b=0$
the derivative is zero. Finally specialize all but one variable
at positive reals. Conjugation forces all roots of the remaining
real stable univariate polynomial to be real, and the coefficient
condition rules out positive roots.
\end{proof}

\begin{lemma}[One variable of the capacity inequality]\label{lem:cap}
For $r\ge2$, suppose $p$ is homogeneous of degree $r$ in $r$
variables, stable with nonnegative coefficients and positive
capacity. Put $p_1=\partial_{x_r}p|_{x_r=0}$. Then
\[
 \operatorname{cap}(p_1)\ge
 \left(\frac{r-1}{r}\right)^{r-1}\operatorname{cap}(p).
\]
\end{lemma}
\begin{proof}
Fix the other positive arguments and write $f(t)$ for the
remaining polynomial. Put $A=\inf_{t>0} f(t)/t>0$. A zero
at the origin must be simple, in which case $f'(0)\ge A$ by
taking $t\downarrow0$. If $f(0)>0$, Lemma~\ref{lem:stable}
allows the factorization
\[
 f(t)=f(0)\prod_{j=1}^r(1+\alpha_jt),\qquad
 \alpha_j\ge0,\quad S=\sum_j\alpha_j=f'(0)/f(0).
\]
Use zeros for missing degrees. A constant polynomial would have
$A=0$, so $S>0$. The arithmetic-geometric mean inequality gives
$f(t)\le f(0)(1+St/r)^r$. At $t=r/((r-1)S)$ this yields
$A\le f'(0)(r/(r-1))^{r-1}$. Divide by the product of the
fixed arguments and take the infimum.
\end{proof}

\begin{theorem}[van der Waerden bound]\label{thm:vdw}
For an $N$ by $N$ doubly stochastic matrix $T$,
$\per T\ge N!/N^N$.
\end{theorem}
\begin{proof}
Following the capacity proof of Gurvits \cite{Gurvits}, take
\[
 p(x)=\prod_{i=1}^N\sum_v T_{iv} x_v.
\]
Each factor has positive imaginary part on the stability domain.
Weighted AM--GM and the column sums give $p(x)\ge\prod_v x_v$
for positive $x$. Equality holds at the all-ones vector.
The coefficient of $x_1\cdots x_N$ is $\per T$. Extract it by
successive operations in Lemma~\ref{lem:cap}, using
Lemma~\ref{lem:stable} at each step. The last linear polynomial
has its coefficient equal to its capacity, and the factors multiply
to
\[
 \prod_{r=2}^N ((r-1)/r)^{r-1}=\frac{N!}{N^N}.
\]
This proves the theorem of Egorychev and Falikman in the form
needed here.
\end{proof}

\subsection{A matching law with concentration}

The next estimate is elementary once both permanent inequalities
are available. It is stated separately because the distribution
proportional to products of stochastic entries need not have the
entries themselves as its marginals.

\begin{lemma}[Diffuse rows]\label{lem:diffuse}
Let $P$ be a nonnegative matrix of order $N$ with each row sum
one and every entry at most $b\le1/2$. Then
\[
 \per P\le \exp(-N+O(N b\log(e/b))).
\]
\end{lemma}
\begin{proof}
Let $r=\lfloor1/b\rfloor\le N$. Each row belongs to the polytope
of probability vectors with entries at most $1/r$. The extreme
points are uniform vectors on $r$ positions. To see this, any
two coordinates strictly between the endpoints can be perturbed
in opposite directions, while a single strict coordinate is
incompatible with the unit sum. The permanent is linear in each
row separately. Replacing rows by maximizing extreme points
successively and using Lemma~\ref{lem:breg} gives
\[
 \per P\le r^{-N}(r!)^{N/r}.
\]
Stirling's estimate and $1/(2b)\le r\le1/b$ prove the result.
\end{proof}

For doubly stochastic $T$ let $\nu_T$ assign a bijection $\sigma$
from the rows to the columns probability
\[
 \nu_T(\sigma)=\frac{\prod_i T_{i,\sigma(i)}}{\per T}.
\]
For a function $f$ on cells write
$F(\sigma)=\sum_i f(i,\sigma(i))$ and
$F_T=\sum_{i,v}T_{iv}f(i,v)$.

\begin{proposition}[Statistics under the product weights]\label{prop:tilt}
Suppose $|f|\le1$ and $T$ is doubly stochastic with maximum
entry at most $b\le1/(2e^2)$. For $0<s\le1$,
\[
 \nu_T\{|F-F_T|\ge sN\}
 \le 2\exp\{-s^2N/2+O(Nb\log(e/b))\}.
\]
The bound is uniform in the function and in the matrix.
\end{proposition}
\begin{proof}
Tilt the entries by multiplying $T_{iv}$ by $e^{t f(i,v)}$ for
$|t|\le1$. The resulting row sums $r_i(t)$ lie between
$e^{-1}$ and $e$. The second derivative of $\log r_i(t)$ is
the variance of $f(i,\cdot)$ under the tilted and normalized
row. This variance is at most one because the values lie in
$[-1,1]$. Therefore
\[
 \sum_i\log r_i(t)\le tF_T+Nt^2/2 .
\]
The tilted matrix normalized by its row sums has entries at most
$e^2 b$. By Lemma~\ref{lem:diffuse}, the log permanent of the
unnormalized tilted matrix is at most
\[
 tF_T+Nt^2/2-N+O(N b\log(e/b)).
\]
Subtract $\log\per T\ge\log(N!/N^N)\ge-N$ and subtract $tF_T$.
The result bounds the log moment generating function of
$F-F_T$ under $\nu_T$. Use $t=s,-s$ for the two tails.
\end{proof}

In our setting take $b=2BK/N$. For large $m$ this is at most
$C L^{1-a}$ by \eqref{eq:scales}. Since $x\log(e/x)$ is
increasing below one,
\begin{equation}\label{eq:tiny}
 b\log(e/b)=O(L^{1-a}\ell)=o(\eta^2),\qquad
 N\eta^2\longrightarrow\infty.
\end{equation}
The second assertion follows from $N\ge\rho m^2/(A_0L)$.
Thus for every good first placement, uniformly over the choice
of $T$ in Corollary~\ref{cor:t}, a set of $\nu_T$-probability
$1-o(1)$ satisfies
\begin{equation}\label{eq:empirical}
 \left|\frac1N\sum_i f(i,\sigma(i))-\overline f_W\right|
 \le 2\delta+3\eta\qquad(f\in\mathcal F).
\end{equation}
Indeed apply Proposition~\ref{prop:tilt} with $s=\eta$ to each
function restricted to the unused columns and use
\eqref{eq:tmarg}. The functions may be related to each other.
The union bound needs only that their number is fixed.

\subsection{From weights to an unweighted count}

\begin{proof}[Proof of Theorem~\ref{thm:boards}]
Use a first placement supplied by Corollary~\ref{cor:good}.
Let $\mathcal M$ be the set of completions supported by $T$
satisfying \eqref{eq:empirical}. Their total product weight is at
least
\[
 \sum_{\sigma\in\mathcal M}\prod_i T_{i,\sigma(i)}
      \ge(1-o(1))\per T\ge(1-o(1))\frac{N!}{N^N}.
\]
For an individual member, \eqref{eq:tentry} and positivity of the
selected entries give
\begin{align*}
 \log\prod_i T_{i,\sigma(i)}
 &\le -N\log N-N\log(1-\delta)\\
 &\hspace{7mm}+\sum_i\left(z_{i,\sigma(i)}
                       +\log^*w_{i,\sigma(i)}\right).
\end{align*}
The last sum is at most $\Psi+O(N(1+z_*)\xi)$ by
\eqref{eq:empirical} for the two additional functions in
$\mathcal F$. Indeed their target sums after restoring their scales
are exactly the two contributions to \eqref{eq:cost}. The
denominator correction $-N\log(1-\delta)$ is $O(N\xi)$.
Divide the total weight by the upper bound for one member to obtain
at least
\[
 N!\exp\{-\Psi-O(n(1+z_*)\xi)\}
\]
distinct completions. Each satisfies the required restrictions
because the support of $T$ lies in that of $Q$.

Finally there are $n!/N!$ injections and the fraction
\eqref{eq:fraction} costs $O(n\beta+n/m^2)+o(1)$ in the negative
logarithm. This is absorbed by the stated error for fixed $a$.
Each full bijection determines its first placement uniquely,
so multiplication gives \eqref{eq:generalcount}.
\end{proof}

\begin{remark}[Why controlling statistics is useful]
If $W$ is constant on its support and $z_{iv}$ is constant,
\eqref{eq:tentry} alone bounds every product by the same expression.
Otherwise a matching can choose cells with large $z_{iv}$ more
often than their frequency under the matrix $W$. The estimate for
$z$ prevents such a matching from determining our count. The
analogous estimate for $\log^*w$ changes a worst-case bound involving
$\log B$ into the row relative entropy. Even when no extra
statistics are requested, the two auxiliary statistics serve
different purposes.
\end{remark}

\section{Lists, scores and robustness}\label{sec:lists}

We give applications in which the additional conditions change
the answer in ways that the plain packing count does not measure.
All graphs in the first two subsections have the bipartition and
degree hypotheses of Theorem~\ref{thm:main}. Keep $N=|Y|\ge n/2$
and put $a_i=|R_i|$, $b_v=|C_v|$.

\subsection{Regular lists}

For each $i\in Y$ let $S_i\subseteq V$ be a list of possible
images. Suppose $|S_i|=\alpha n$ and every $v$ belongs to
$\alpha N$ lists. Write $J$ for the $N$ by $n$ zero-one incidence
matrix of the lists. The parameter $\alpha$ may depend on $n$,
but assume it is bounded away from zero.

\begin{corollary}\label{cor:lists}
Suppose $\sigma_2(J)\le(1-\kappa)\alpha\sqrt{Nn}$ for a fixed
$\kappa>0$. If $\lambda\le L-6\ell$, there are at least
\begin{equation}\label{eq:listcount}
 n!\,\alpha^N\exp\left(
 -\frac{1}{\alpha n^2}\sum_{i\in Y}a_i\sum_{v\in S_i}b_v-o(n)
 \right)
\end{equation}
packings with $\sigma(i)\in S_i$ for every $i\in Y$.
\end{corollary}
\begin{proof}
Use the full conflict rectangles and the preference matrix $J/\alpha$.
The row and column requirements are exactly the assumed list
sizes and multiplicities. The part of $\Psi$ coming from the
logarithm is $N\log(1/\alpha)$, and the other part is the
displayed double sum. Apply Theorem~\ref{thm:boards}.
\end{proof}

If $F$ is regular, the degree cost in \eqref{eq:listcount} is
$\Phi(H,F)$ for every such system of lists. If $H$ has constant
degree on $Y$, the column multiplicity condition gives the same
simplification irrespective of the degrees of $F$. For irregular
degrees on both sides the double sum measures the correlation
between the two degrees under allowed placements.

\begin{example}[Lists forbidding corresponding groups]
Fix $b\ge3$. Partition each side of the incidence matrix into
$b$ equal groups and forbid the $b$ corresponding rectangles.
Here $\alpha=1-1/b$. The matrix $J/\alpha$ vanishes on column
vectors summing to zero in each group. On the normalized group
indicators its rescaling by $1/\sqrt{Nn}$ is the $b$ by $b$
matrix with diagonal zero and every other entry $1/(b-1)$.
This matrix is symmetric with eigenvalue one on constants and
$-1/(b-1)$ on their orthogonal complement. The spectral condition
of Corollary~\ref{cor:lists} follows, allowing a fixed positive
fraction of all cells in each row to be forbidden.
\end{example}

The gap assumption is used for extension after a random first
placement. To see a failure without it, take even $n,N$, with
$N=n/2$, split the rows in half and the columns in half, and
allow only corresponding halves. The row and column counts are
correct with $\alpha=1/2$. Take both graphs empty. A necessary
condition for extension is $|Z\cap V_1|=N/2$, where $V_1$ is
the first half of the image set. Its probability is
\[
 \frac{\binom{n/2}{n/4}^2}{\binom{n}{n/2}}=O(n^{-1/2}).
\]
The parameter bounds may be taken as $d=D=\lfloor\sqrt n\rfloor$.
The conclusion about typical injections would fail. In this example
one can still count all completions by prescribing the correct
sizes in advance. Section~\ref{sec:anchored} treats a related model
with predetermined spaces for the two injections.

\subsection{Choosing weights to reduce the cost}

The contribution of a preference matrix need not be a penalty.
By paying a bounded entropy cost per vertex one can sometimes
remove a positive fraction of a degree cost of order $\log m$
per vertex.

\begin{proposition}[Degree rearrangement]\label{prop:degree}
Let $u_i=a_i/d$, $v_j=b_j/D$ and let $\bar u,\bar v$ denote
their means over the respective sides of size $N,n$. Write
$V_u,V_v$ for their variances with respect to the uniform measures.
For $0<\theta\le1/2$ and $\lambda\le L-6\ell$,
\begin{align}
 \log(P(H,F)/n!)\ \ge\
 -\Phi(H,F)+N V_uV_v(\lambda\theta-\theta^2)-o(n).
 \label{eq:variancegain}
\end{align}
The error is uniform over the indicated values of $\theta$.
\end{proposition}
\begin{proof}
Take
\[
 w_{ij}=1-\theta(u_i-\bar u)(v_j-\bar v).
\]
The entries lie between $1/2$ and $3/2$ and the margins are
unchanged. Besides the constant singular direction, the only
possible singular value of $W/\sqrt{nN}$ is
$\theta\sqrt{V_u V_v}\le1/2$ by the rank-one formula.
The mean cost from boards in \eqref{eq:cost} becomes
\[
 N\lambda(\bar u\bar v-\theta V_u V_v).
\]
Here $N\lambda\bar u\bar v=\Phi(H,F)$. To bound the log term
use $w\log w\le w(w-1)$ and sum over all entries. The linear
part sums to zero, leaving at most $N\theta^2 V_u V_v$. The
general theorem gives \eqref{eq:variancegain}.
\end{proof}

The saving in this proposition does not follow from replacing
the two maximum degrees by mean degrees in a sufficient condition.
The maximum degrees are still used in the hypotheses. The saving
occurs in the number of placements once these hypotheses hold.

\begin{example}[A gain of order $n\log m$]
Let $m$ grow and choose $n$ to be the least multiple of $8m$
at least $m^2/(L-6\ell)$. In each graph take disjoint copies of
$K_{m,m}$ covering half the vertices and make the rest isolated.
Split the isolates of $H$ equally between $X$ and $Y$. Both
normalized degree distributions in Proposition~\ref{prop:degree}
are uniform on $\{0,1\}$. Thus $V_uV_v=1/16$ and $\lambda\sim L$.
Taking $\theta=1/2$ saves $N\lambda/32-O(N)$ in the logarithm
relative to the unweighted lower bound. In particular a cost
formula that is sharp for some graphs need not be close for every
degree distribution.
\end{example}

One may choose any finite number of preference matrices satisfying
the uniform hypotheses and take the best lower bound. More precisely
the constants in Theorem~\ref{thm:boards} do not depend on the
entries beyond the specified bounds and the gap. Hence the same
lower bound with the infimum of $\Psi$ holds for the count without
statistic restrictions over any nonempty class of matrices with
the same allowed support and these fixed parameter bounds. To see
this, apply the theorem to each matrix separately, using the same
error bound. No simultaneous success event for the different
matrices is needed.

\subsection{A finite type variational formula}

For applications with a bounded number of vertex types the
preference can also be chosen by a finite-dimensional variational
problem. We give a version with bounded costs after removing row
and column terms. A large additive cost in every row need not
prevent a uniformly bounded optimum.

Partition $Y$ into nonempty classes of proportions $p_i$,
$i=1,\ldots,s$, and $V$ into classes of proportions $q_j$,
$j=1,\ldots,t$, with all proportions at least a fixed $b>0$.
Let $\zeta_{ij}$ be the average of $z$ in the corresponding
rectangle. Assume
\[
 \zeta_{ij}=A_i+B_j+c_{ij},\qquad |c_{ij}|\le C.
\]
The real numbers $A_i,B_j$ may depend on the size of the
instance. Let $\mathcal D$ denote all nonnegative tables $x$
with row sums $p$ and column sums $q$.

\begin{theorem}\label{thm:type}
In the conflict model with $a=6$ and no list restrictions, the
count of admissible bijections is at least
\[
 n!\exp\left(-N\min_{x\in\mathcal D}
 \sum_{ij}x_{ij}\left(\zeta_{ij}+
            \log\frac{x_{ij}}{p_iq_j}\right)-o(n)\right).
\]
There is a unique minimizing table $x^*$. The counted subfamily
can be required to have the proportions of all types of matched
pairs within $O(\xi)$ of $x^*$, measured among the $N$ final
matches.
\end{theorem}
\begin{proof}
The feasible set is compact and contains the strictly positive
product table. The objective is continuous at zero with the
usual convention, and strictly convex. A minimizer with a zero
entry is impossible. Moving a small proportion $\epsilon$ of the
way toward the product table gives a negative contribution of
order $\epsilon|\log\epsilon|$ from zero entries and changes
positive entries by $O(\epsilon)$ for that instance.

The row and column terms do not affect the minimizer. Varying
the four entries at the corners of any two by two rectangle
with signs $+,-,-,+$ shows that the derivative of
$\sum x_{ij}(c_{ij}+\log(x_{ij}/(p_iq_j)))$ is additive in the
two indices. Indeed a matrix with all such alternating
differences zero is the sum of its first column and first row
minus its top left entry. It follows that
\[
 w_{ij}:=\frac{x^*_{ij}}{p_iq_j}=a_i' b_j' e^{-c_{ij}}
\]
for positive numbers $a_i',b_j'$. The row constraint gives
$a_i'=1/\sum_j q_j b_j'e^{-c_{ij}}$, so the ratio of any two
$a_i'$ lies between $e^{-2C}$ and $e^{2C}$. For each $j$ the
ratio of any two $w_{ij}$ in the column is thus at most $e^{4C}$.
Their $p$-weighted mean is one. Consequently
$e^{-4C}\le w_{ij}\le e^{4C}$.

Lift this table to the original rectangle by repeating its entries
on each pair of types. It has the required margins and a uniform
gap. Indeed subtract the constant matrix of entries
$\epsilon_0=e^{-4C}/2$ and divide by $1-\epsilon_0$.
The result is nonnegative with the same margins. Its normalized
operator norm is one by the Cauchy--Schwarz argument following
Definition~\ref{def:template}. On the centered space the original
normalized matrix therefore has norm at most $1-\epsilon_0$.
Finally evaluate $\Psi$ by grouping its entries into types, and
take the individual type indicators for the functions in
\eqref{eq:stats}. There are at most $b^{-2}$ of these. This gives
both assertions.
\end{proof}

This calculation is a finite matrix scaling argument. It produces
a particular lower bound and a class of injections realizing its
type proportions. It does not identify the law of the types
under the uniform distribution on all packings. In particular
the average costs $\zeta_{ij}$ need not account for finer
structure within the type rectangles.

\section{Conflicts between colored edges}\label{sec:colors}

\subsection{A matrix of forbidden pairs of colors}

Let $H$ be bipartite with sides $X,Y$. Give its edges colors
$1,\ldots,g$ and those of $F$ colors $1,\ldots,g'$ with both
numbers fixed. Let $J\subseteq[g]\times[g']$ be a relation.
A bijection is legal if whenever an edge of $H$ maps to an edge
of $F$, its pair of colors is outside $J$. Write $a_{ic}$ for
the number of neighbors of $i\in Y$ along edges of color $c$,
and $b_{ve}$ for the analogous counts in $F$. Write $H_c,F_e$
for the spanning color subgraphs.

\begin{theorem}[Color conflicts]\label{thm:colors}
Use $d,D$ to bound the total degrees, and suppose
\[
 \lambda\le A_0 L,\qquad
 \max_{i,v}\frac1n\sum_{(c,e)\in J}a_{ic} b_{ve}\le L-a\ell
\]
for a fixed $a\ge4$. The number of legal bijections is at least
\[
 n!\exp\left\{-\frac{2}{n^2}\sum_{(c,e)\in J}
       e(H_c)e(F_e)-O(n(1+z_*)\xi)\right\},
\]
where $z_*$ is the displayed maximum. In particular the error
in the exponent is $o(n)$ when $a\ge6$.
\end{theorem}
\begin{proof}
At each $i,v$ partition both neighborhoods by the incident edge
colors, and include in $\cB_{iv}$ exactly the products specified
by $J$. The products are disjoint, so the normalized area is the
sum in the hypothesis. For each $c$ one has
$\sum_i a_{ic}=e(H_c)$, whereas $\sum_v b_{ve}=2e(F_e)$.
Use the all-ones preference matrix in Theorem~\ref{thm:boards}.
\end{proof}

For example, suppose the forbidden pairs consist of equal colors
and each color accounts for at most $1/g$ of the degree bound
at every vertex of $H$, with $g=g'$. Then regardless of how
the colors are distributed at vertices of $F$ we have
\[
 z_{iv}\le(d/g)\sum_e b_{ve}/n\le\lambda/g.
\]
Thus $\lambda\le g(L-a\ell)$ suffices. If both graphs are regular
with an equal split into $g$ regular subgraphs, exactly a
$1/g$ fraction of the mean collision cost survives.

\subsection{A family of graph constraints on the same bijection}

Suppose $H_1,\ldots,H_b$ share the same vertex set and bipartition,
and $F_1,\ldots,F_b$ share the same image set. Multiple membership
of a single edge is allowed. We seek one bijection packing $H_t$
against $F_t$ for every $t$. Counting multiplicities directly in
a product of degree sequences could greatly overstate the
restriction, particularly when most constraints repeat.

For a nonempty subset $S$ of $[b]$ write $H[S]$ for the graph
of edges belonging to precisely the graphs with indices in $S$,
and define $F[T]$ likewise. Let $d,D$ bound the degrees of the
two simple unions. Write $d_i(S)$ and $D_v(T)$ for the corresponding
membership pattern degrees.

\begin{corollary}\label{cor:simul}
For fixed $b$ suppose $dD/n\le A_0 L$ and
\[
 \max_{i\in Y,\,v\in V}
 \sum_{S\cap T\ne\varnothing}d_i(S)D_v(T)
        \le n(L-6\ell).
\]
There are at least
\[
 n!\exp\left\{-\frac{2}{n^2}\sum_{S\cap T\ne\varnothing}
                e(H[S])e(F[T])-o(n)\right\}
\]
simultaneous packings.
\end{corollary}
\begin{proof}
Use membership patterns as colors on each union graph. There
are at most $2^b-1$ colors per side. A collision is illegal
exactly when the two patterns intersect. Apply
Theorem~\ref{thm:colors}.
\end{proof}

The index $b$ is fixed in this corollary. Treating an unbounded
collection by simply assigning a different color to every pattern
would change the power of the histogram factor in
Lemma~\ref{lem:hist}. The following refinement allows the number
of constraints to grow when the local descriptions stay short.

\begin{proposition}[Local patterns]\label{prop:localpatterns}
The conclusion of Corollary~\ref{cor:simul} holds without a bound
on $b$ if the number of different nonempty patterns incident with
each individual vertex is at most a fixed constant $g$. Patterns
need not be consistent between different neighborhoods, in the
sense that the numerical indices assigned to the classes at
different vertices may differ.
\end{proposition}
\begin{proof}
At a vertex $i\in Y$ partition the union neighborhood according
to membership in its local list of at most $g$ patterns. Do the
same at a vertex $v$ in the image set. For this pair of vertices,
include precisely the products whose actual pattern sets meet.
This is allowed in Definition~\ref{def:boards} because the product
selection can depend on both vertices. The area still has the
stated expression, and summation uses the actual patterns over
the whole graphs. The proof of Theorem~\ref{thm:boards} depends
only on the number of local classes.
\end{proof}

For instance take a collection indexed by the edges of an
auxiliary graph. At each guest vertex only those index subsets
obtained by selecting a common incident category might occur,
even when the number of categories represented globally grows.
The proposition is useful precisely because the independent
labels used in its row calculation are chosen afresh for each
row. There is no need for a global partition of the guest into
boundedly many classes.

\subsection{A directed version}

The same argument works with directed edges. For specificity,
suppose $H$ is a directed graph with no loops whose underlying
simple graph is bipartite, and $F$ is any loopless directed graph.
A pair of opposite arcs may occur in either graph. We wish to
prevent a guest arc from mapping to a host arc with the same
orientation.

At $i\in Y$ label each undirected neighbor with a nonempty subset
of $\{+,-\}$ according as $i$ has an outgoing or incoming arc
there, or both. At each $v$ do the same. The relation of
nonempty intersection of labels gives the forbidden board.
Thus Theorem~\ref{thm:boards} applies with $g=3$, using degree
bounds for the underlying simple graphs. In the special case
of oriented graphs with no opposite arcs the condition becomes
\[
 \max_{i,v}\bigl(d_H^+(i)d_F^+(v)+d_H^-(i)d_F^-(v)\bigr)
 \le n(L-a\ell)
\]
in addition to the full product bound $\lambda\le A_0 L$.
Since each directed edge of $F$ has one head and one tail, the
leading cost then simplifies to
\[
 \Psi=\frac{e(H)e(F)}{n^2}
\]
where edges now mean arcs. This differs by a factor of two
from the undirected formula. When opposite arcs are allowed,
using the intersection of patterns counts each forbidden cell
once even if both directions would forbid it.

\section{Sparse restrictions inside the first part}\label{sec:internal}

A graph of unbounded chromatic number need not require a different
placement argument if it has an independent part and sufficiently
few conflicts inside its complement. We give explicit parameters
to clarify what is meant by sufficiently few.

\begin{theorem}\label{thm:internal}
Let $H$ have a partition $X,Y$ with $Y$ independent,
$N=|Y|\ge\rho n$, and maximum degree across the partition at
most $d$ on both sides. Let $F$ have maximum degree at most $D$.
Use $m=\min(d,D)$ and suppose $\lambda\le L-a\ell$, $a\ge4$.
If
\begin{equation}\label{eq:internal}
 \Delta(H[X])D\le (n-1)/m^2,
\end{equation}
then for all sufficiently large $m$,
\[
 P(H,F)\ge n!\exp\left\{-\Phi(H,F)
                    -O(n(1+\lambda)\xi)\right\}.
\]
\end{theorem}
\begin{proof}
Use full conflict rectangles for the crossing edges. For each
edge $xy$ inside $X$, take the two prescriptions carrying its
endpoints to the endpoints of each edge of $F$ in the two
possible orders. Let $b=\Delta(H[X])$. For a given $x$ the
mass of prescriptions incident with it is at most
\[
 b\cdot 2e(F)/(n(n-1))\le bD/(n-1).
\]
For a given image $v$ this sum is at most
$2e(H[X])D/(n(n-1))\le bD/(n-1)$. These are the two separate
bounds in \eqref{eq:sparse}. The leading board cost from the
crossing edges is $2e(H[X,Y])e(F)/n^2$, where $H[X,Y]$
denotes the spanning bipartite subgraph of crossing edges. The
additional restriction under \eqref{eq:internal} costs
$O(n/m^2)$ in the probability bound. The desired conclusion
follows since the crossing cost is at most $\Phi(H,F)$.
\end{proof}

\begin{example}[Unbounded chromatic number at logarithmic product]
For growing integer $m$ take $n=2m^5$, $D=m$,
$d=\lfloor(n/m)(L-6\ell)\rfloor$, and split the guest into
two halves of size $m^5$. Between them use $d$ cyclic shifts
of a matching, which is possible since $d<m^5$ eventually.
Place a clique of order $m^2$ inside $X$. Its maximum internal
degree $m^2-1$ satisfies \eqref{eq:internal}. The chromatic
number is at least $m^2$. The actual maximum degree is
$d+m^2-1$, whose product with $D$ divided by $n$ is
$L-6\ell+o(1)$. The theorem supplies the count for every
$F$ of maximum degree at most $m$, including regular ones.

In particular a high chromatic number alone need not force loss
of a constant factor in this structured example. The clique can
also be replaced by disjoint cliques of the same size covering
$X$, without affecting the internal degree bound. The restriction
on where these edges may occur is important.
\end{example}

\begin{corollary}[Sparse prohibitions on the initial injection]
In Theorem~\ref{thm:internal} replace the right side of
\eqref{eq:internal} by $(n-1)/(2m^2)$. Forbid any additional
pairs $x\mapsto v$ for $x\in X$ such that each $x$ and each $v$
belongs to at most $n/(2m^2)$ of the pairs. The count in the
theorem still holds for the remaining packings.
\end{corollary}
\begin{proof}
Each forbidden pair has probability $1/n$. Their additional
mass at either kind of point is therefore at most $1/(2m^2)$.
The other half of \eqref{eq:sparse} is available for the
internal edges.
\end{proof}

The proof in this section uses the initial exclusions only through
their probability budget. In contrast, the condition $Y$
independent is used to express the remaining problem by one
perfect matching. For an edge within $Y$, the legality of the
cell $(i,v)$ may depend on the column chosen for another row.
Such a pair of decisions is invisible to the candidate matrix.

\section{Prescribed sides and simultaneous completions}\label{sec:anchored}

In the preceding model, $Z$ is whatever the initial injection
leaves behind. There is a second natural model in which we
are given two bipartite graphs on prescribed sides and may
permute within each side only. Treating this merely as lists
in the earlier model gives zero columns and destroys the
margin estimates. We give a version allowing several such
problems to share their first permutation.

\subsection{An anchored family}

Fix an integer $s\ge1$ and a constant $0<\rho\le1$. Let $X,V_0$
have size $n$, and let $Y_j,V_j$ have size $N_j$ for
$1\le j\le s$, with
\[
 \rho n\le N_j\le n/\rho.
\]
All the sets are disjoint. Let $H_j$ be a bipartite graph on
$X,Y_j$ and $F_j$ a bipartite graph on $V_0,V_j$. A placement
consists of one bijection $\pi:X\to V_0$ and bijections
$\sigma_j:Y_j\to V_j$. We require that for each $j$ the
combined map pack $H_j$ against $F_j$. Assume
$\Delta(H_j)\le d$ and $\Delta(F_j)\le D$ for every $j$.
There is no requirement that the neighborhoods of a fixed
$x$ in different graphs be unrelated.

\begin{theorem}[One common permutation]\label{thm:anchor}
For fixed $a\ge4$ and sufficiently large $m$ satisfying
$\lambda=dD/n\le L-a\ell$, the number of these placements is at
least
\begin{align}
 n!\left(\prod_{j=1}^s N_j!\right)
 \exp\left(-\sum_{j=1}^s\frac{e(H_j)e(F_j)}{nN_j}
               -O_{s,\rho,a}(n(1+\lambda)\xi)\right).
 \label{eq:anchoredcount}
\end{align}
If $\log n=o(L\ell)$, a fraction tending to one of the
bijections $\pi$ admit the corresponding number of completions,
with $n!$ omitted.
\end{theorem}

\begin{proof}
We verify each step that changes when the exposure set is a
whole side. For a fixed $j$ let $i$ range over $Y_j$ and $v$
over $V_j$. All $R_i$ lie in $X$ and all $C_v$ lie in $V_0$.
The board now lives on $X\times V_0$, which has $n$ sites in
each direction. Thus
\[
 z_{iv}=|R_i||C_v|/n,\qquad
 Q^{(j)}_{iv}=N_j^{-1}e^{z_{iv}}
           \ind\{\pi(R_i)\cap C_v=\varnothing\}.
\]
There is no column restriction or sampling of unused sites.
The normalization in the compensation uses $n$ and the
normalization of the matrix uses $N_j$. Confusing these
dimensions would give a different main term in the count.

In the row tests use the functions one and $z_{iv}/(1+\lambda)$,
with targets equal to their averages over $V_j$.
The corresponding column tests use the constant one.
In Lemma~\ref{lem:hist} there may now be as many as $n/\rho$ tests
for one sampled neighborhood. This only changes the upper bound
on the total mean to $2n/\rho$ and the bound on the bias by the
same fixed factor. Each site is still read at most $D$ times
in the row calculation for this $j$, and at most $d$ times in
the column calculation. Demand tolerance $\rho\eta n/10$ on
these sums. The two probability bounds in
Corollary~\ref{cor:local} follow with adjusted constants.
The forced-image proof works without any modification to the
sets of removed tests.

Insert the local atoms from all $s$ systems into the same list.
A point is in at most $sm$ sampled domains. For an image point
the total mass is at most $s m\beta/\rho$ since there are at
most $sn/\rho$ tests. Thus
$\omega\le s m\beta/\rho$ and the probability of avoiding all
local failures is at least $\exp(-4sn\beta/\rho)$. The opposite
failures have vanishing conditional probability by
\eqref{eq:scale2}. This yields the required row, column and
score margins simultaneously.

For the trace of one $Q^{(j)}$, there is no membership event for
column labels. Apply Lemma~\ref{lem:avoid} with no removed pairs,
so the cost is $\exp(-|\mathcal U|/n+o(1))$. Each trace event
uses at most $km$ pairs of the common permutation, and the same
local comparison holds. The labeling space has both sides of
size $N_j$ and its normalization $N_j^{2k}$ cancels exactly.
The intersection counts used in Lemma~\ref{lem:forest} are
bounded by $d^2,D^2$ as before. Dividing by $N_j$ in either
direction costs a factor at most $1/\rho$ compared with
division by $n$. All geometric losses in
Lemma~\ref{lem:overloss} still have denominator $n$.
Thus the moment estimate and its comparison with the constant
direction hold for each $j$. The number of systems is fixed,
so the trace and margin conditions hold jointly with conditional
probability tending to one. We have not used independence
between the systems.

For each such $\pi$ use the cut and permanent arguments on
each matrix of order $N_j$. The error bounds there are
unchanged because $N_j$ and $n$ are comparable. The target
sum of the unscaled costs for the $j$-th problem is
\[
 \frac1{N_j}\sum_{i\in Y_j,v\in V_j}z_{iv}
  =\frac1{nN_j}\sum_i|R_i|\sum_v|C_v|
  =\frac{e(H_j)e(F_j)}{nN_j}.
\]
Both degree sums now count each edge once. For a fixed first
bijection the choices of the $\sigma_j$ form a Cartesian product,
so the numbers of completions multiply. Multiplication by
the number of good first bijections proves
\eqref{eq:anchoredcount}. The stated growth condition makes
$n\beta$ tend to zero.
\end{proof}

\begin{corollary}[Balanced bipartite hosts]\label{cor:parts}
Let $G$ be a bipartite graph with sides of size $n$ and
minimum degree at least $n-D$. Every bipartite graph $H$ on
prescribed sides of size $n$ and maximum degree at most $d$ has
at least
\[
 (n!)^2\exp\left(-e(H)\frac{n^2-e(G)}{n^2}-o(n)\right)
\]
side-preserving embeddings into $G$ when $m$ tends to infinity
and $dD/n\le L-6\ell$.
\end{corollary}
\begin{proof}
Apply the preceding theorem for $s=1$ to the bipartite
complement of $G$ between its two sides.
\end{proof}

In particular the logarithm of the probability cost for fixed
sides is bounded above by the expected number of conflicts
under independent random permutations of the sides, up to $o(n)$.
A single random permutation across all the vertices would have
a different collision probability and need not map either side
to the required side.

\subsection{An application to a prescribed partition}

Let $X,Y_1,\ldots,Y_s$ be the classes of a graph with all edges
between $X$ and the remaining classes, and let the host have
corresponding classes $V_0,V_1,\ldots,V_s$. Let the bipartite
part of the host between $V_0$ and $V_j$ have missing degree
at most $D$ on both sides. If the maximum degree of each individual
guest part is at most $d$, Theorem~\ref{thm:anchor} applies
regardless of the total degree on the central class $X$.
For equal class sizes this permits total degrees $sd$ on $X$
and $sD$ in the corresponding complement at $V_0$.

This conclusion has a precise scope. The common bijection
on $X$ is chosen once, after all $s$ graphs are specified.
One cannot infer that the first bijection works for every graph
that could later be presented. For example, after seeing $\pi$
one can prescribe a neighborhood of a new vertex to hit
particular forbidden sets. Moreover, requiring a \emph{common}
second bijection would lead to the pattern conflicts in
Corollary~\ref{cor:simul} instead of a product of counts.
The distinction is between repetitions of the first decision
and repetitions of both decisions.

\section{Counting after changes to the candidate graph}\label{sec:resilience}

In a successful first placement, a later restriction might remove
some of the available pairs. Proposition~\ref{prop:delete}
gave a criterion for retaining a fractional perfect matching.
Here we quantify its effect on the number of completions.

\begin{theorem}\label{thm:resilience}
In Theorem~\ref{thm:boards}, fix any injection satisfying the
initial exclusions and the matrix estimates. Delete a set of
entries of $Q$ whose original sum in every row and column is
at most $b_0$, where $0\le b_0+\eta\le1/(320k)$. For every
such choice the number of remaining admissible completions is
at least
\[
 N!\exp\left(-\Psi-
 O\bigl(n(1+z_*)k(\eta+b_0)\bigr)\right).
\]
One may impose the statistics in \eqref{eq:stats} with error
$O(k(\eta+b_0))$.
\end{theorem}
\begin{proof}
Zero out the selected entries to obtain $P$. By
Proposition~\ref{prop:delete} there is a doubly stochastic $T$
on its support with $(1-\delta')T\le P\le Q$ and
$\delta'=160k(\eta+b_0)\le1/2$. In particular
$\max T_{iv}\le 2BK/N$. Its row distance from $Q$ is at most
$2\delta'+\eta$, so every statistic in the proof of
Theorem~\ref{thm:boards}, including $z/(1+z_*)$ and the
normalized log preference, is within $2\delta'+2\eta$ of its
target in the sense of \eqref{eq:tmarg}. Proposition~\ref{prop:tilt}
and \eqref{eq:tiny} give an additional error of at most $\eta$
for a set of matchings of product probability $1-o(1)$. Use
$-\log(1-\delta')\le2\delta'$ to bound their individual weights
as before. This proves the required lower bound with constants
uniform over the deletion patterns.
\end{proof}

There is no union bound over patterns in this theorem. The
successful injection is a deterministic certificate for all
of them, while the set of counted completions can depend on
the pattern. In particular taking $b_0=\eta$ retains the
order of both errors in Theorem~\ref{thm:boards}.

\begin{corollary}\label{cor:many}
For the usual graph model each good initial placement admits
at least
\[
 1+\left\lfloor\frac{N}{640 k K}\right\rfloor
\]
pairwise edge-disjoint perfect matchings in the candidate graph
for sufficiently large $m$. These completions share their initial
injection and any two of them disagree everywhere on $Y$.
\end{corollary}
\begin{proof}
Each previously chosen matching uses one entry per row and
column of weight at most $K/N$. When at most
$\lfloor N/(640kK)\rfloor$ have been chosen, their removal
therefore costs at most $1/(640k)$ per row and column.
For large $m$, $\eta\le1/(640k)$. Apply
Theorem~\ref{thm:resilience} to select the next matching.
\end{proof}

A different way to obtain many disjoint completions is to use
the entry cap in Corollary~\ref{cor:t} without conditioning on
previous choices. It gives a stronger existence bound for a
simultaneous choice. The advantage of the deletion result is that
it applies to \emph{any} previous choices of the indicated number.

\begin{proposition}\label{prop:factor}
For each placement in Corollary~\ref{cor:t}, the support of
$Q$ contains a spanning regular bipartite subgraph of degree
\[
 r=\left\lfloor\frac{(1-\delta)N}{BK}\right\rfloor .
\]
Consequently it admits $r$ pairwise disjoint perfect matchings.
\end{proposition}
\begin{proof}
The entries of $rT$ are at most one by \eqref{eq:tentry} and
$Q_{iv}\le BK/N$. The row and column sums equal $r$. Place
unit capacities on support edges and capacities $r$ on edges
from the source and to the sink. The feasible fractional flow
of value $rN$ implies an integral one of that value by integral
max-flow. This is an $r$-regular subgraph. Repeatedly apply
Hall's theorem and remove the matching to decompose it.
\end{proof}

The size of the factor can be close to the least candidate
degree. If $H$ is regular bipartite and $F$ regular with the
stated degrees, all nonzero entries of $Q$ equal
$e^\lambda/N$. Replacing $K$ by $e^\lambda$ in the proof
of Proposition~\ref{prop:factor} yields degree at least
$\lfloor (1-\delta)Ne^{-\lambda}\rfloor$. By the margins every
candidate degree is at most $(1+\eta)Ne^{-\lambda}$.
The rounding error is negligible since $N/K$ tends to infinity.
Thus for a good injection the largest degree of a spanning
regular subgraph is $(1+o(1))Ne^{-\lambda}$.

\subsection{An entropy upper bound for a fixed injection}

For regular graphs one can also close the gap between the
lower and upper count \emph{conditional on a good first placement}.
Rare initial placements can be much more favorable, so the same
upper bound does not automatically hold over all injections.

\begin{theorem}\label{thm:regular}
Suppose $H$ is regular of positive degree $d$ and bipartite,
$F$ is regular of degree $D$, and the hypotheses of
Theorem~\ref{thm:main} hold with $a\ge4$. For every good first
placement given by \eqref{eq:rows}--\eqref{eq:trace}, the number
$C_\pi$ of completions satisfies
\[
 \log C_\pi = \log(N!)-N\lambda+O(N\xi).
\]
\end{theorem}
\begin{proof}
Here $N=n/2$ by double counting the crossing edges. On every
supported entry of $T$ one has $T_{iv}\le
e^\lambda/(N(1-\delta))$. Divide the permanent lower bound
by the $N$-th power of this entry bound, giving
$C_\pi\ge N!e^{-N\lambda}(1-\delta)^N$.

For the upper bound each candidate row has size $r_i$ in
$[(1-\eta)Ne^{-\lambda},(1+\eta)Ne^{-\lambda}]$. Apply
Lemma~\ref{lem:breg} to the binary support matrix. Stirling's
bound gives
\begin{align*}
 \log C_\pi
 &\le\sum_i\left(\log r_i-1+O(\log(r_i+1)/r_i)\right)\\
 &\le N\log N-N\lambda-N+
    O(N\eta+e^\lambda\log(N+1)).
\end{align*}
Since $K\log(N+1)/N=o(\xi)$ by the lower bound on $n$,
the claimed estimate follows.
\end{proof}

In particular at $a=4$ the additive logarithmic error in this
regular case is already $o(n)$. The same reasoning applies
without regularity if the compensation separates into row
and column factors. We make that observation precise next.

\subsection{Costs with no interaction term}

For the ordinary graph problem suppose $a_i$ is constant on
$Y$ or $b_v$ is constant on $V$. In the latter case $z_{iv}$
is constant along each row and every completion has the same
total compensation. In the former case it is constant along
each column, and the total depends on the unused set. The row
test for the cost gives its mean over candidates, which can
be compared to the uniform sum over $Z$ using the column margins.

\begin{corollary}\label{cor:onesided}
In either of the two cases just described, at $a=4$ or larger
one has $P(H,F)\ge n!\exp(-\Phi(H,F)-o(n))$. The family of good initial
placements can be chosen with the proportion in
Theorem~\ref{thm:typical} so that each has completion count with
logarithm $\log(N!)-\Phi(H,F)+o(n)$.
\end{corollary}
\begin{proof}
Let $S$ denote the total cost of any completion. When $z$ is
constant along each row, $S=\Phi(H,F)$. When $z_{iv}=z_v$
is constant down each column, $S=\sum_{v\in Z}z_v$.
Prior to conditioning, $Z$ is a uniform $N$-subset and
$\Ex S=\Phi(H,F)$. By transposition coupling as in
Lemma~\ref{lem:restrict},
\[
 \Prb(|S-\Phi(H,F)|>N/L)
 \le 2\exp(-cN/L^4)
\]
since $0\le z_v\le L$. The right side is $o(\exp(-4n\beta))$.
Thus the additional condition $|S-\Phi(H,F)|\le N/L$ costs
$o(1)$ in probability given $\good$, and the fraction bound
is preserved.

For the lower estimate every supported product of $T$ is at
most $e^S/(N(1-\delta))^N$. For the upper estimate apply
Lemma~\ref{lem:breg} to the rows in the row-constant case and
to the columns in the column-constant case. The corresponding
degrees have the form $(1+O(\eta))Ne^{-z}$, with the relevant
constant $z$ in each row or column, and are all at least
$(1-\eta)N/K$. The Stirling error summed over the $N$ factors
is $O(K\log(N+1))=o(N)$. This gives
$\log C_\pi=\log(N!)-S+o(n)$ as required. Summing the lower
bound over the indicated first placements proves the result.
\end{proof}

The additional condition in this proof is useful because
the general statistic error multiplied by the largest cost
need not tend to zero at $a=4$. Conditioning on the total
of a column function over a uniform sample permits a smaller
error without changing any of the trace estimates.

\section{Sharp exponential costs and typical failure}\label{sec:coupon}

We address three questions with different quantifiers. The first
asks for a lower bound on the number of packings valid for all
input pairs. The second asks whether a typical first injection
works. The third asks whether a successful injection exists.
An obstruction to the second need not be an obstruction to the
third.

\subsection{Sharpness in the counting theorem}

\begin{theorem}\label{thm:sharp}
Fix $a\ge6$. There are sequences with $d=D=m\to\infty$ and
$\lambda=L-a\ell+o(1)$ satisfying \eqref{eq:maincondition}, for
which
\[
 \log(P(H,F)/n!)=-\Phi(H,F)+o(n).
\]
One may take $H$ to be a union of copies of $K_{m,m}$.
\end{theorem}
\begin{proof}
Take $n$ the least multiple of $2m$ at least
$m^2/(L-a\ell)$. The rounding changes the quotient $m^2/n$
by at most $O(L^2/m)=o(1)$, and only decreases it.
Let $H$ consist of $n/(2m)$ copies of $K_{m,m}$.
Let $F$ be the random graph on $n$ vertices with independent
edge probability $p=(m-m^{2/3})/n$. The sum of the probabilities
that a vertex has degree above $m$ or below $m-3m^{2/3}$
is at most $2n\exp(-c m^{1/3})=o(1)$ by the binomial Chernoff
bound \cite{AS}. Hence we can require simultaneously that
$\Delta(F)\le m$ and its average degree is $m+O(m^{2/3})$.

For a fixed bijection the images of distinct edges of $H$ are
distinct possible edges of $F$. Independence gives the exact
first moment
\[
 \Ex P(H,F)=n!(1-p)^{nm/2}.
\]
Markov's inequality gives a realization with the required degrees
and at most twice this count. For that realization,
\begin{align*}
 \log(P(H,F)/n!)
 &\le\log 2-\tfrac12 nmp
  =-m^2/2+O(m^{5/3}),\\
 \Phi(H,F)&=m^2/2+O(m^{5/3}).
\end{align*}
As $m^{5/3}=o(n)$, Theorem~\ref{thm:main} supplies the
opposite bound to the required accuracy.
\end{proof}

The first moment fixes the coefficient in the cost
$2e(H)e(F)/n^2$. It does not force the degree product in
\eqref{eq:maincondition} to be optimal. Indeed the first moment
used here is exponentially large in much of the range beyond
the theorem.

\subsection{Hitting all forbidden cliques}

Let $F$ be the union of $t$ cliques of the same order $b$.
A candidate $i$ in the second part of the guest has no possible
image if its neighbors have been placed in all $t$ cliques.
An unused point in a touched clique is distinct from the image
of a neighbor and is adjacent to that image. This last distinction
is necessary since the forbidden graph has no loops.

We use a coupon estimate in a form that permits conditioning
on earlier neighborhoods. A population is divided into $t$
nonempty boxes with probabilities $p_1,\ldots,p_t$ given by
their proportions. A sample of $m$ distinct objects is taken
without replacement. Define
\[
 \psi=h\min_j p_j,\qquad h=m-m^{2/3}.
\]

\begin{lemma}\label{lem:coupon}
For $m$ sufficiently large and $\psi\ge\log 2$, the probability
that all boxes are hit is at least
\[
 \exp(-2t e^{-\psi})-\exp(-c m^{1/3})
\]
for an absolute $c>0$, provided the population has at least
$m$ objects.
\end{lemma}
\begin{proof}
Make independent draws with replacement from the population.
The first $m$ distinct objects appear in uniform order without
replacement. They include every object seen in the first $m$
draws. Thus the desired probability is at least that for $m$
independent draws.

Independently choose a Poisson number $P$ of draws with mean
$h$. Then the box counts are independent Poisson variables with
means $hp_j$. For example their joint generating function is
\[
 \exp\left(h\left(\sum_jp_j x_j-1\right)\right)
   =\prod_j\exp(hp_j(x_j-1)).
\]
The chance that each is positive is at least
$(1-e^{-\psi})^t\ge\exp(-2t e^{-\psi})$.
Whenever all boxes are hit by time $P$ and $P\le m$, they
are also hit by time $m$. The exponential Markov bound
$\Prb(P>m)\le\exp(-m\log(m/h)+m-h)$ is at most
$\exp(-c m^{1/3})$ by $\log(1/(1-u))\ge u+u^2/2$ for
$u=m^{-1/3}$. Subtracting this error proves the lemma.
\end{proof}

\begin{theorem}[Failure of a typical first injection]\label{thm:failure}
Fix a real $c_0$ with $1<c_0<2$. There are bipartite graphs
$H$ and graphs $F$ with $m=\min(\Delta(H),\Delta(F))$ tending
to infinity, of orders polynomially bounded in $m$, such that
\[
 \frac{\Delta(H)\Delta(F)}n=L-c_0\ell+o(1).
\]
They pack, but the probability that a uniform injection of the
smaller specified part of $H$ extends tends to zero.
\end{theorem}
\begin{proof}
Let
\[
 t=\left\lfloor\frac m{L-c_0\ell}\right\rfloor,\qquad
 b=m^4,\qquad n=tb .
\]
Let $F$ have $t$ disjoint cliques of order $b$. In $H$ use
$m$ vertex-disjoint stars with $m$ leaves each and make
every remaining vertex isolated. Put the $m^2$ leaves in $X$
and all other vertices, including the $m$ centers, in $Y$.
Thus $D=b-1$, $d=m$ and
\[
 \lambda=\frac mt(1-1/b)=L-c_0\ell+o(1).
\]
Here $m/t$ differs from $L-c_0\ell$ by $O(L^2/m)$.
A packing exists by putting all leaves into one clique, all
centers into another, and then placing the isolates arbitrarily.

Expose the images of each group of $m$ leaves in turn. Whatever
has been seen so far, each clique retains at least $b-m^2$
points, so its residual proportion is at least
$(1-m^{-2})/t$. The quantity $\psi$ in Lemma~\ref{lem:coupon}
is therefore at least
\[
 \frac mt(1-m^{-1/3})(1-m^{-2})
     =L-c_0\ell+o(1).
\]
Uniformly in this history, the conditional probability of
touching all cliques in the next sample is at least
\[
 p_*=\tfrac12\exp(-C L^{c_0-1})
\]
for a sufficiently large constant $C$. Indeed
$t e^{-\psi}=O(L^{c_0-1})$ and the Poisson error in the lemma
is negligible compared with this lower bound. Because $c_0<2$,
$mp_*\to\infty$. Iterating conditional probabilities, the
probability that no group touches all the cliques is at most
$(1-p_*)^m\le e^{-mp_*}=o(1)$. If any group does so, its
center has no possible image. This proves the assertion.
\end{proof}

The stars in Theorem~\ref{thm:failure} have only one vertex to
place after their leaves. On this example there is also a
converse concerning the typical placement.

\begin{proposition}\label{prop:couponupper}
In the same construction with any fixed $c_0>2$, the probability
of extension tends to one.
\end{proposition}
\begin{proof}
For one star, the marginal distribution of its $m$ leaf images
is a uniform sample without replacement from all $n$ points.
Take $m$ independent draws. Conditional on no repeated point,
they have this distribution. The conditioning event has
probability at least $1-\binom m2/n=1-o(1)$.

Take now a Poisson sample of mean $m+m^{2/3}$ with replacement.
As in the proof of Lemma~\ref{lem:coupon}, the chance it hits
all boxes is at most
\[
 \exp\left(-t\exp(-(m+m^{2/3})/t)\right)
 =\exp\left(-(1+o(1)) L^{c_0-1}\right).
\]
The chance its size is at least $m$ tends to one by Chebyshev's
inequality. Since the probability of hitting all boxes is
nondecreasing in the number of independent draws, dividing
by that latter probability gives an upper bound for exactly
$m$ draws. Dividing once more by the probability of no repeated
point gives $o(1/m)$ for the original sample, since
$c_0-1>1$. A union bound over the stars suffices.

If every group misses a clique, choose any such clique for
each center. Each retains at least $b-m^2>m$ points after
all leaf images have been placed. Even if all centers choose
the same clique they can be placed greedily at distinct points.
The remaining isolated vertices cause no restriction.
\end{proof}

\subsection{The transition window for the stars}

The number of groups that meet all cliques has a limiting
distribution on a finer scale. In particular the two leading
terms $L-2\ell$ alone place the construction on the side where
a typical injection extends.

\begin{theorem}\label{thm:window}
Keep the stars and cliques of Theorem~\ref{thm:failure}, with
$b=m^4$. For a fixed real number $s$ take
\[
 u=L-2\ell+\frac{2\ell+s}{L},\qquad
 t=\lfloor m/u\rfloor.
\]
The number of centers with no available image after placing
the leaves converges in distribution to a Poisson random
variable of mean $e^s$. In particular the probability of
extension tends to $\exp(-e^s)$. If instead $u=L-2\ell$,
the extension probability tends to one.
\end{theorem}
\begin{proof}
Expose the groups of leaves in a fixed order. At every draw,
including within the current group, the conditional probability
of each specified clique is
\[
 \frac{b-a_j}{tb-a}=\frac{1+O(m^{-2})}{t},
 \qquad 0\le a_j\le a\le m^2,
\]
where $a_j$ and $a$ are the number of used points in that
clique and in the population. Accordingly the probability of
each ordered sequence of $m$ clique labels, conditional on any
history through the previous group, is
$t^{-m}(1+O(m^{-1}))$. Summation gives the same relative
precision for the event of hitting all cliques, even though
that event is rare.

For independent uniform labels write $Q_m$ for the probability
of hitting them all in $m$ draws. With $h_\pm=m\pm m^{2/3}$,
monotonicity and the Poisson comparison of
Lemma~\ref{lem:coupon} give
\[
 (1-e^{-h_-/t})^t-e^{-c m^{1/3}}
 \le Q_m\le
 (1-e^{-h_+/t})^t+e^{-c m^{1/3}} .
\]
Indeed the upper comparison loses at most the probability
that a Poisson variable of mean $h_+$ is below $m$, bounded
by the exponential Markov inequality with a negative parameter.

In either case $m/t=u+O(L^2/m)$ and
$h_\pm/t=u+o(1/L)$. Hence
\begin{align*}
 t e^{-h_\pm/t}
 &= \frac{L^2}{u}
    \exp\left(-\frac{2\ell+s}{L}\right)+o(1)\\
 &=\bigl(L+2\ell+O(\ell^2/L)\bigr)
    \left(1-\frac{2\ell+s}{L}+O(\ell^2/L^2)\right)+o(1)\\
 &=L-s+o(1).
\end{align*}
Also $t e^{-2h_\pm/t}=O(L^3/m)=o(1)$. Taking logarithms
of the two product terms in the comparison gives
$Q_m=(1+o(1))e^s/m$. The additive errors are negligible on
this scale.

Consequently the conditional probabilities of failure of the
successive centers, given even the full history of preceding
groups, lie between $(e^s-\epsilon_m)/m$ and
$(e^s+\epsilon_m)/m$ with $\epsilon_m\to0$. One can generate
each indicator by comparing a fresh independent uniform
variable with its conditional probability, then sample the
group conditionally on this indicator and the past.
Using the same uniforms for the two constant thresholds
sandwiches the count between two binomial variables with
the same Poisson limit. The argument at the end of
Proposition~\ref{prop:couponupper} identifies extension
exactly with a zero count.

For $u=L-2\ell$ the calculation instead gives
$t e^{-h_\pm/t}=L+2\ell+o(1)$. The resulting probability
per group is $(1+o(1))/(mL^2)$. A union bound proves the
last assertion.
\end{proof}

The coefficient two is specific to the size of this family of
tests. Theorem~\ref{thm:failure} shows why a theorem asserting
typical extension uniformly for polynomial orders cannot simply
replace the logarithmic correction by $o(\log\log m)$.

\subsection{A large order obstruction at a fixed product}

The assumption comparing $\log n$ with $L\ell$ can matter even
well within the product range if the first part is chosen as
a prescribed set of leaves. Here is an elementary example in
which the total number of tests grows much faster than in
Theorem~\ref{thm:failure}.

\begin{proposition}\label{prop:huge}
There are graphs as in Theorem~\ref{thm:main}, with
$\lambda\to1$, which pack but for which a typical injection of
the prescribed smaller part fails to extend.
\end{proposition}
\begin{proof}
For integer $m$ let $r=\lceil e^{4m}\rceil$, $b=4r$ and
$n=mb$. Use $m$ cliques of order $b$ in $F$, and $r$ disjoint
stars of $m$ leaves in $H$ with remaining vertices isolated.
Again let $X$ consist of the leaves. Its size is $n/4$. We have
$\lambda=m(b-1)/n=1-1/b$.

Consider only the first $\lfloor r/m\rfloor$ groups of leaves.
At most $r$ points have been used at any time in this part of
the exposure. Each clique consequently retains at least $3r$
points. The chance of hitting all $m$ cliques on the next $m$
draws is at least
\[
 m!\left(\frac{3}{4m}\right)^m
 \ \ge\ \left(\frac{3}{4e}\right)^m.
\]
For this estimate fix an ordering of the cliques and require
successive draws to hit just that order. Each next target is
still untouched in this group. The events for different orders
are disjoint. The product of this probability bound with
$\lfloor r/m\rfloor$ tends to infinity. As before, with
probability tending to one some center cannot be placed.

Yet an explicit packing sends the $mr$ leaves into any
$\lceil m/4\rceil$ cliques and puts all centers into another
clique. All remaining points can be matched to isolates.
\end{proof}

This example also clarifies the use of the permutation local
lemma in a counting statement. It would be unreasonable here
to demand probability tending to one for the first injection.
The fraction bound \eqref{eq:fraction} allows a vanishing
fraction, and its logarithmic cost can still be absorbed by
the error in Theorem~\ref{thm:main}.

\section{Scope of the estimates and further questions}\label{sec:scope}

\subsection{Quantitative dependence on the loss}

There are two separate losses in the counting argument. For
the trace moment, strong joins cost a factor of order
$k L/m$ each in the probability bound. Choosing their positions
costs another factor $O(k^2)$ per join before the factorial
saving. An identification can give back a factor $K$ in the
weight. Thus the series parameter in \eqref{eq:series} has
order $k^3 L K/m$. With $k$ on the order of $L/\ell$ this
explains the role of four logarithmic powers. The extra factor
$K$ at a tree is then paid for by $(k-1)!$. If $a$ is decreased
below four while this scale and this enumeration are retained,
the term with one strong join is no longer controlled by that
bound. This identifies a limitation of the estimate, not an
example of failure of the theorem at a smaller correction.

For the matching step the margin error is multiplied first by
$O(k)$ and then by the scale of the costs. In the proof the
first multiplication occurs in \eqref{eq:largecut} when the
deficiency is only a fraction of order $1/k$ of the small
side. The second occurs in the product bound in the proof of
Theorem~\ref{thm:boards}. They have different effects. A
constant compensation eliminates the latter multiplication as
in Theorem~\ref{thm:regular}. In the irregular case, improving
only the trace estimate might give a larger range of existence
without the same improvement in the exponential error.

The use of boundedly many colors also has a quantitative origin.
The loss $(s+1)^{g/2}$ in Lemma~\ref{lem:hist} is charged once
per local event, not once per position of a walk. For local
tests its logarithm is $O(gL)$, to be compared with a deviation
exponent of order at least $L\ell$. For opposite tests it is
$O(g\log n)$, to be compared with \eqref{eq:scale2}. As a
consequence one can allow a small amount of growth in $g$.

\begin{corollary}\label{cor:grow}
Theorem~\ref{thm:boards} continues to hold along sequences with
$g=o(\ell)$, all other fixed parameters as in its statement.
\end{corollary}
\begin{proof}
The histogram bound follows from two absolute Stirling constants
and $g+1$ factorials. Thus its multiplicative constant is at most
$C^{g+1}$ for an absolute $C$. No other bound in the proof of
Lemma~\ref{lem:hist} depends on the number of colors. For local
tests the logarithm of the factor is $o(L\ell)$. For the
opposite tests,
\[
 \frac{(g+1)m^2\log(n+1)}{nL^2\ell}=o(1)
\]
by evaluating the decreasing function $\log(n+1)/n$ at the
smallest allowed order $m^2/(A_0L)$. The local and opposite
tail bounds therefore still hold with reduced fixed constants.
The remaining steps use only incidence and area bounds.
\end{proof}

In particular Corollary~\ref{cor:simul} allows any number of
constraints $b$ with $2^b=o(\ell)$, and
Proposition~\ref{prop:localpatterns} permits more when each
vertex sees few distinct patterns.

\subsection{Questions}

\begin{question}
For fixed $\varepsilon>0$ and each fixed $C>0$, does the
typical extension conclusion for the ordinary bipartite graph
problem hold for $n\le m^C$ and
$\lambda\le L-(2+\varepsilon)\ell$?
\end{question}

The example in Theorem~\ref{thm:failure} makes the analogous
uniform assertion with $2-\varepsilon$ false for some polynomial
orders. In testing the question it matters that a particular
bipartition is given. Reversing some components exchanges which
vertices need to have their candidate sets controlled by the
first injection.

\begin{question}
Can the error in \eqref{eq:maincount} be reduced to $o(n)$ at
$a=4$ for all degree distributions?
\end{question}

Proposition~\ref{prop:degree} suggests one way to approach this
question. If the two variances have a substantial product, one
may have an entropy saving to spend. If one variance is tiny,
the costs nearly depend on one index. A difficulty is that
the statistic error in \eqref{eq:stats} is additive and is not
automatically small compared with a tiny variance.

\begin{question}
Is there a fixed $\varepsilon>0$ for which
$dD\le(1+\varepsilon)n\log m$ always suffices for existence
when $m$ is large and $H$ is bipartite?
\end{question}

The typical-placement examples have explicit packings and hence
cannot answer this question. The nonpacking examples of
\cite{ABSS,KKZ} are relevant at the level of the order of
magnitude. Separating the best constant for existence from
the best constant for a random first injection appears to
require understanding atypical placements.

\begin{question}
Which neighborhood hypotheses allow a count at the same scale
as Theorem~\ref{thm:main} for triangle-free guests?
\end{question}

The existence result for triangle-free graphs in \cite{KKZ}
provides a natural comparison. Our extension in
Theorem~\ref{thm:internal} allows large cliques but constrains
their location. A triangle-free graph need not admit an
independent part of positive constant proportion. Even when
one is given, the internal degree of its complement may
violate \eqref{eq:internal} by a large factor. A treatment by
several injections would have to track how the remaining
distributions change under each earlier matching.

\section*{Disclosure}
This manuscript was prepared with substantial AI assistance in
the development of the arguments, literature search, writing and
review. The proofs are mathematical arguments. No formal verification
or numerical experiment is claimed.

\end{document}